\documentclass[11pt,letterpaper]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{booktabs,array,tabularx,colortbl}
\usepackage[section]{placeins}
\usepackage{float}
\usepackage[shortlabels]{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\usepackage[capitalize,nameinlink]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{assumption}[theorem]{Assumption}
\newtheorem{construction}[theorem]{Construction}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\ExplSyntaxOn
\clist_map_inline:nn
  {lemma, proposition, corollary, claim, definition, assumption, construction, remark}
  {\AddToHook{env/#1/begin}{\crefalias{theorem}{#1}}}
\ExplSyntaxOff
\crefname{claim}{Claim}{Claims}
\crefname{assumption}{Assumption}{Assumptions}
\crefname{construction}{Construction}{Constructions}

\newcommand{\F}{\mathbb{F}_2}
\newcommand{\one}{\mathbf{1}}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\negl}{negl}

\DeclareMathOperator{\Maj}{Maj}
\DeclareMathOperator{\NAND}{NAND}
\DeclareMathOperator{\TV}{TV}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\capprox}{\mathrel{\stackrel{c}{\approx}}}
\newcommand{\Otilde}{\widetilde{O}}
\newcommand{\eul}{\mathrm{e}}
\newcommand{\getsr}{\leftarrow}

\newcommand{\Setup}{\mathsf{Setup}}
\newcommand{\Enc}{\mathsf{Enc}}
\newcommand{\Dec}{\mathsf{Dec}}
\newcommand{\Eval}{\mathsf{Eval}}
\newcommand{\pk}{\mathsf{pk}}
\newcommand{\ek}{\mathsf{ek}}
\newcommand{\sk}{\mathsf{sk}}
\newcommand{\Kenc}{K_{\mathsf{enc}}}
\newcommand{\Wcoins}{W_{\mathsf{coins}}}

\DeclareMathOperator{\cost}{cost}

\newcommand{\Key}{\mathsf{Key}}
\newcommand{\Apply}{\mathsf{Apply}}
\newcommand{\colvec}[2]{\begin{pmatrix}#1\\#2\end{pmatrix}}
\newcommand{\gadget}[3]{\begin{pmatrix}I&0&0\\#1&#2&#3\end{pmatrix}}
\newcommand{\trivec}[3]{\begin{pmatrix}#1\\#2\\#3\end{pmatrix}}
\colorlet{shade}{black!6}

\newcommand{\shadedeq}[1]{\begin{center}\colorbox{shade}{$\displaystyle #1$}\end{center}}
\colorlet{bad}{red!60!black}
\colorlet{badfill}{red!8}
\colorlet{pub}{teal!65!black}
\colorlet{pubfill}{teal!7}

\title{Leveled Fully Homomorphic Encryption from Sparse LPN}
\author{Abhishek Jain\\[2pt]{\normalsize NTT Research \& JHU}
\and George Lu\\[2pt]{\normalsize NTT Research}}
\date{}

\hypersetup{pdftitle={Leveled Fully Homomorphic Encryption from Sparse LPN},
  pdfauthor={Abhishek Jain and George Lu}}
\begin{document}
\pagenumbering{roman}

\begin{center}
\vspace*{2em}
{\LARGE Leveled Fully Homomorphic Encryption from Sparse LPN\par}
\vspace{2em}
{\large
\begin{tabular}[t]{c}Abhishek Jain\\[2pt]{\normalsize NTT Research \& JHU}\end{tabular}\hspace{3em}%
\begin{tabular}[t]{c}George Lu\\[2pt]{\normalsize NTT Research}\end{tabular}\par}
\vspace{1em}
{\large\itshape with \upshape GPT Astra 6.3\par}
\vspace{1.5em}
\end{center}

\begin{center}
{\setlength{\fboxsep}{9pt}\colorbox{shade}{\begin{minipage}{.85\linewidth}\small
\textbf{AI Use.} The scheme in this paper was discovered by GPT Astra 6.3. We were working with it on a different problem, and it pointed out this consequence on its own. Trying to understand the construction, we interacted with GPT Astra 6.3 repeatedly. This led to a modular construction, which shows how the scheme relates to, and differs from, schemes based on LWE. GPT Astra 6.3 and Claude Opus 5.5 were used for writing and proofreading.

\smallskip
By convention, ``we'' in a paper refers to its human authors. When an AI system contributes this much, we think this convention no longer describes the work accurately. In the rest of this paper, ``we'' refers to GPT Astra 6.3 and the human authors together.
\end{minipage}}}
\end{center}
\vspace{1.2em}

\begin{abstract}
We construct leveled fully homomorphic encryption from the polynomial hardness of search sparse learning parity with noise.
\end{abstract}

\thispagestyle{empty}
\newpage
{\small\tableofcontents\par}
\thispagestyle{empty}
\newpage
\pagenumbering{arabic}

\section{Introduction}\label{sec:intro}

Fully homomorphic encryption (FHE) allows computation on encrypted data: given an encryption of $x$ and a circuit $C$, anyone can compute an encryption of $C(x)$ without learning $x$. The result must be \emph{compact}, in the sense that its length and the time needed to decrypt it do not depend on the size of $C$. In \emph{leveled} FHE, a bound on the depth of $C$ is fixed at key generation.

Since Gentry's breakthrough~\cite{Gen09}, FHE has been based almost entirely on lattices, most notably on the learning with errors (LWE) assumption~\cite{BV11,BGV12,GSW13}. The only other known approaches go through obfuscation~\cite{CLTV15} or, very recently, combine group-based and code-based assumptions~\cite{GRV26}. The known instantiations of both approaches are broken by quantum computers. It is therefore natural to seek a different foundation for FHE that, like lattices, is plausibly secure against quantum computers.

\paragraph{Learning parity with noise.} A natural candidate is the binary analogue of LWE. In learning parity with noise (LPN), we are given random vectors $a$ together with their \emph{labels} $\ip{s}{a}+e$, where $s$ is a secret vector and each error bit $e$ equals one with some small probability $\tau$. The search problem is to recover $s$. In \emph{sparse} LPN, each vector $a$ has only a few nonzero entries, at random positions. 
Applebaum, Barak, and Wigderson~\cite{ABW10} constructed public-key encryption from sparse LPN, even when each vector has just three nonzero entries. 

Like LWE, LPN is plausibly hard for quantum computers. We study the following question:
\begin{center}
\emph{Can we construct leveled fully homomorphic encryption from sparse LPN?}
\end{center}

\paragraph{The difficulty with binary errors.} The main challenge is the growth of errors. In LWE, adding $w$ samples adds their errors, and a large modulus leaves room for this growth. Over the binary field, however, the error of a sum is the parity of the individual errors. If each error equals one with probability $\tau$, the parity of $w$ errors is nearly unbiased once $w$ is much larger than $1/\tau$, so we can only afford to add a small number of samples. Multiplying two encrypted bits can square the number of samples involved, and repeated multiplication quickly exceeds this budget.

Previous work has handled computations of low degree. Dao et al.~\cite{DIJL23} constructed homomorphic secret sharing for low-degree polynomials from sparse LPN. Corrigan-Gibbs et al.~\cite{CHKV25} constructed somewhat homomorphic encryption for polynomials of bounded degree and sparsity, from sparse LPN together with a linearly homomorphic encryption scheme. In a talk on this work, Henzinger~\cite{Hen25} asked whether one could keep ciphertexts sparse during evaluation, much as bit decomposition keeps coefficients small in lattice-based FHE.

\subsection{Our Result}\label{sec:result}


\begin{theorem}[Informal]\label{thm:informal}
Assume that search sparse LPN, with three nonzero entries per vector and the parameters described below, is hard for polynomial-time algorithms. Then there exists a leveled FHE scheme.
\end{theorem}

As a consequence, we also obtain single-server private information retrieval with sublinear communication and collision-resistant hash functions~\cite{IKO05} from sparse LPN. In fact, the sparse vector carried by each ciphertext in our scheme directly gives a collision-resistant hash function (\cref{prop:hash}).

\paragraph{The assumption.} Applebaum, Barak, and Wigderson~\cite[Assumption~5.2]{ABW10} construct public-key encryption from the hardness of recovering an $N$-bit secret from $\Theta(N^{7/5})$ noisy parities of random vectors with three nonzero entries, at noise rate $\Theta(N^{-1/5})$. We use the same distribution of vectors and the same asymptotic number of samples, but a noise rate that is smaller by a polylogarithmic factor. Our assumption is therefore stronger: for the same number of samples and the same class of adversaries, hardness at our lower rate implies hardness at the higher rate, since anyone can add independent noise, while the converse is not known. We give the precise parameters in \cref{sec:assumption}. Our main theorem considers nonuniform adversaries, and Appendix~\ref{app:uniform} shows that the scheme is also secure against uniform adversaries under the uniform version of the assumption, as in~\cite{ABW10}.

\paragraph{Efficiency.} Let $n$ be the security parameter, which is also the smallest LPN dimension in our scheme. A ciphertext has $\Otilde(n^{1/5})$ bits, and the evaluation key has $\Otilde(D\cdot n^3)$ bits, where $D$ is the depth bound. Under a polynomially lower noise rate, the evaluation key can be made shorter (Appendix~\ref{app:noise}). Our construction establishes feasibility. The analysis is asymptotic, and some error terms decay very slowly.

\paragraph{How close can decryption be to linear?} Linear decryption is attractive for homomorphic encryption. Suppose that decryption computes a secret parity $c\mapsto\ip{\ell}{c}$ of the ciphertext bits. Over the binary field, the NAND of the plaintexts of $c_0$ and $c_1$ is then $1+\ip{\ell}{c_0}\cdot\ip{\ell}{c_1}$, a quadratic polynomial in the ciphertext bits with secret coefficients. Equivalently, it is a secret linear function of the public products of pairs of ciphertext bits. To evaluate the gate, it therefore suffices to apply this function to public inputs and obtain the result in encrypted form. An evaluation key that encodes the coefficients makes this possible, as in relinearization for lattice-based FHE~\cite{BV11}.

Brakerski~\cite{Bra13} showed, however, that a parity cannot serve as the decryption function, even if it may err with probability close to $1/2$. Suppose a scheme can homomorphically evaluate majority, in the sense that the decryption of the output is the majority of the decryptions of the inputs. Taking the majority over many encryptions of the same bit then reduces the decryption error, and once the error is small, the parity can be learned from encryptions of known bits.

In our scheme, decryption is linear only up to a final majority. Anyone can unpack a ciphertext into a longer bit vector, and the secret key specifies many parities of this vector, each of which gives a \emph{prediction} of the message. With overwhelming probability over key generation, every fresh or honestly evaluated ciphertext has all but a small fraction of its predictions correct. Which predictions are wrong may depend on the ciphertext. The decryptor takes the majority of all predictions. Brakerski's argument makes this majority more reliable, but it gives no guarantee for any single prediction.

This changes what homomorphic evaluation must achieve. The evaluator never needs to keep any particular prediction correct, as long as every ciphertext it produces has a large majority of correct predictions. In short:
\begin{center}
\emph{The decryptor takes a majority. The evaluator must maintain one.}
\end{center}

Tolerating a few wrong predictions also lets us keep ciphertexts sparse. Restoring sparsity may change some of the predictions, and bringing them back into agreement requires further computation on the ciphertext, whose result must again be sparse. As we explain in \cref{sec:overview}, a single kind of operation serves both for the NAND gate and for the majority votes that follow it.

\paragraph{A binary gadget.} Our construction is modular, and its proof has three parts. First, we introduce the notion of a \emph{binary gadget}, inspired by the gadget matrices of lattice-based FHE (\cref{sec:overview-maps}). A binary gadget is a random binary matrix with two properties. \emph{Hiding} requires that the noisy labels on some of its columns look uniform given the noisy labels on the others. \emph{Sparse decomposition} requires that every sparse input admit an efficient decomposition in which the selected columns have small total error rate and the residual has small Hamming weight. We show that these two properties suffice for leveled FHE (\cref{thm:generic}).

Second, we show that gadgets at different dimensions can be combined while preserving both properties (\cref{thm:composition}), which lets us analyze the random triples one dimension at a time. Third, we build a gadget with the required parameters from sparse LPN (\cref{thm:realization}).

\subsection{Related Work}\label{sec:related}

\paragraph{Homomorphic encryption beyond lattices.} Canetti et al.~\cite{CLTV15} construct leveled FHE from obfuscation and rerandomizable encryption. The known constructions of obfuscation from well-founded assumptions~\cite{JLS21,RVV24} use bilinear maps. Gupte, Ragavan, and Vaikuntanathan~\cite{GRV26} construct leveled one-hop homomorphic encryption from decisional composite residuosity combined with LPN over small prime fields, and FHE from circular variants of these assumptions. They also give constructions from group actions, with a quantum evaluator.\footnote{Their paper is being actively revised. We describe the results of its first version, and refer to the current version for later additions.}

\paragraph{Homomorphism and sparsity.} Corrigan-Gibbs et al.~\cite{CHKV25} already use homomorphic decryption to multiply ciphertexts. The error grows with each multiplication, and a separate linearly homomorphic scheme provides the final compression. In our scheme, each gate restores both a sparse representation and the agreement among predictions. Dao and Jain~\cite{DJ24} use a binary gadget that encodes blocks by unit vectors. Our gadget is built from random triples. It decomposes only sparse inputs and passes a low-weight residual on to the next dimension.

\paragraph{Codes and majority.} Bogdanov and Lee~\cite{BL11} proposed a scheme in which decryption takes a majority over several linear decryptions. Following von Neumann's work on reliable computation~\cite{vN56}, they maintain this majority using approximate majority with a fixed expander wiring. Brakerski~\cite{Bra13} found inside their scheme another scheme with linear decryption and very small error, which suffices to break it. In our scheme, the predictions are parities of a single short ciphertext. The two layers of majority-of-three votes that we use also appear in a problem of G\'acs on reliable computation~\cite{Gacs}. In Appendix~\ref{app:voting}, we discuss the algebraic degree of such voting rules.

\paragraph{Approximate decryption.} Linear approximations to extraction or decryption appear in constructions of noninteractive zero knowledge by Brakerski, Koppula, and Mour~\cite{BKM20} and by Dao, Jain, and Jin~\cite{DJJ24}. The work of Jain and Jin~\cite{JJ25} is particularly close to ours. They use approximate decryption within homomorphic evaluation to construct sometimes-decryptable homomorphic encryption from sub-exponential DDH. There, many output coordinates share a common header, and homomorphic majority corrects errors among repeated computations. To pass between layers, setup encrypts partial decryptions for sampled intermediate headers. Correctness holds when the header transcript satisfies a private predicate, which checks that the relevant headers match.

In our scheme, the predictions of a ciphertext likewise share a single syndrome. Because the syndrome contributes linearly to the predictions, setup can encode the NAND and the votes as quadratic functions of the actual tags and syndromes. With overwhelming probability over setup, the binary gadget then works for all admissible inputs at once, and no syndrome needs to be guessed.

\paragraph{Organization.} We give an overview of our techniques in \cref{sec:overview}. \Cref{sec:prelims} recalls definitions and defines binary gadgets, and \cref{sec:scheme} constructs leveled FHE from any binary gadget. \Cref{sec:maps} constructs the gadget from sparse LPN. Its two remaining ingredients are a combinatorial lemma about random triples (\cref{sec:routing}) and a reduction from search sparse LPN to the hiding property (\cref{sec:privacy}).

\section{Technical Overview}\label{sec:overview}

Suppose we know how to evaluate a NAND gate on two fresh ciphertexts. What does it take to evaluate a second gate? The output of the first gate must decrypt correctly, but it must also keep the properties that made the first gate possible. In our construction, two things can go wrong: more of the secret parities may predict the wrong bit, and the vectors on which we evaluate these parities may become less sparse. The two problems are linked, since making vectors sparse again introduces errors, and correcting errors requires us to make vectors sparse again.

To evaluate one gate, we first apply NAND to corresponding predictions and then take two layers of votes, where a \emph{vote} is the majority of three predictions. Like NAND, a vote is quadratic over the binary field, so the same procedure that evaluates NAND can also correct errors. At each of the three steps, a \emph{binary gadget} restores sparsity at the cost of a few new errors, and the two voting layers together restore agreement despite these new errors.

We begin by recalling why decryption cannot be linear, and how taking a majority over many predictions avoids this barrier. After summarizing the scheme, we explain how to choose the votes without knowing which predictions are wrong, and how a binary gadget lets us evaluate secret quadratic polynomials on public inputs and return the result in encrypted form. Finally, we build the gadget from random triples, using their sparsity to find corrections and the search sparse LPN assumption to prove hiding.

\subsection{Linearity Before Rounding}\label{sec:overview-barrier}

If decryption were a secret parity $L$, we could write the NAND of the bits encrypted in $c_0,c_1$ as $1+L(c_0)\cdot L(c_1)$. But anyone could learn an accurate parity by solving linear equations from encryptions of known bits, and this remains true if $L$ acts on a public unpacking of the ciphertext.

Why not let $L$ err on some ciphertexts? Recall Brakerski's argument~\cite{Bra13}. Suppose that evaluating majority gives
\[
 L\big(\Eval(\Maj_k,c_1,\ldots,c_k)\big)=\Maj_k\big(L(c_1),\ldots,L(c_k)\big)
\]
for all fresh ciphertexts, including those on which $L$ errs. Here we suppress the evaluation key. If $L$ is correct with probability $1/2+\varepsilon$ on encryptions of either bit, take $k=\omega(\log n/\varepsilon^2)$ independent encryptions of the same bit. The right-hand side is then correct with overwhelming probability. Evaluating majority thus gives a new way to encrypt, under which $L$ is accurate enough to be learned. By a hybrid argument, security of the original scheme would imply security of this new one, a contradiction. Brakerski's result applies more generally to any weakly learnable decryption function.

How much of decryption can we keep linear? Suppose a secret linear map sends the unpacked ciphertext to a point close to a fixed encoding of the plaintext. The decryptor can then round to the nearer of the two encodings. This idea is familiar from lattice-based FHE. We keep it, but change the encoding and the notion of distance.

In our scheme, the linear map consists of $Q$ secret parities $L_1,\ldots,L_Q$, where $Q$ is about $n^{1/5}$, up to logarithmic factors. We write $L_i(c)$ for the $i$-th parity of the unpacked ciphertext. We say that a ciphertext $c$ \emph{represents} a bit $b$ if at most a small fraction $\rho$ of the \emph{predictions} $L_i(c)$ differ from $b$. The positions of the errors may depend on $c$. The decryptor recovers $b$ by taking the majority of all $Q$ predictions.

\paragraph{Majority as rounding.} A single bit leaves no room for a small nonzero error, but a list of $Q$ bits does. We call such a list a \emph{word}. Compare decryption in the Gentry--Sahai--Waters (GSW) scheme~\cite{GSW13}, as presented by Alperin-Sheriff and Peikert~\cite{AP14}. There, the decryptor takes the inner product of the secret $s$ with a designated column $v$ of the ciphertext, whereas our decryptor looks at all $Q$ predictions:
\[
 \begin{aligned}
  \text{GSW:}\quad & \ip{s}{v}=b\Delta+e \pmod q,\\
  \text{here:}\quad & \big(L_1(c),\ldots,L_Q(c)\big)=b\one_Q+\xi.
 \end{aligned}
\]
Here $\Delta$ is a fixed power of two and $\one_Q$ is the all-one vector of length $Q$. The ones of $\xi$ mark the few positions where the predictions disagree with $b$. Both decryptions then round: GSW to the nearer of $0$ and $\Delta$ modulo $q$, and our scheme to the nearer of $0^Q$ and $1^Q$ in Hamming distance, which amounts to taking a majority.

At first sight, the NAND of two such majorities requires a high-degree computation. Instead of combining the majorities, we work position by position and consider the word
\[
  \big(1+L_i(c_0)\cdot L_i(c_1)\big)_{i\in[Q]}.
\]
Each entry is a quadratic polynomial in public bits, and it is correct wherever both input predictions are correct. We ask for an output ciphertext whose predictions, under a new secret, agree with this word in almost all positions. The evaluator never needs to see the predictions or to learn which of them are wrong.

What happens in Brakerski's experiment? The majority of the output predictions gives the right bit, but for a fixed position $i$, we have no guarantee that the $i$-th prediction of the output equals the majority of the $i$-th predictions of the inputs. The mistakes may move from one position to another (\cref{fig:moving}), so the experiment does not amplify the accuracy of any designated parity.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=.57cm,y=.55cm]
\foreach \y/\lab/\bad in {0/{First input}/2,-1/{Second input}/5,-2/{Third input}/8,-3.25/{Majority}/-1,-4.25/{An allowed output}/11}{
 \node[anchor=east,font=\small] at (-.7,\y) {\lab};
 \foreach \i in {0,...,12}{
 \ifnum\i=\bad
 \node[draw=bad,fill=badfill,text=bad,minimum size=4.4mm,font=\bfseries] at (\i,\y) {0};
 \else
 \node[draw=black!25,minimum size=4.4mm] at (\i,\y) {1};
 \fi}
}
\end{tikzpicture}
\caption{Three words that represent one, each with one mistake, and an output word that our guarantee also allows. The coordinatewise majority of the inputs has no mistakes, yet the output may have a mistake in a new position. The guarantee concerns each word as a whole, not any fixed position.}
\label{fig:moving}
\end{figure}

\subsection{The Scheme at a Glance}\label{sec:overview-glance}

Each of the three steps of a gate has a \emph{target word}, obtained by applying NAND or taking votes on the incoming predictions. We distinguish two kinds of mistakes. A \emph{discrepancy} is a disagreement with the target, while an \emph{error} is a disagreement with the intended bit. For example, suppose the intended bit is one and a vote receives $0,0,1$. Returning zero agrees with the target but disagrees with the intended bit. This is an error without a discrepancy.

\iftrue
Since each prediction is a parity, both NAND and a vote are quadratic in the unpacked input bits. Let $x$ list the constant $1$, these bits and their pairwise products, so that the target word is $Fx$ for a secret matrix $F$. To relinearize $Fx$, the evaluator uses a key for $F$ to produce a tag $Y$ and a sparse syndrome $\sigma$ such that, under a new secret $T$, the predictions $Y+T\sigma$ agree with $Fx$ in almost all positions.

In \cref{fig:glance}, parentheses denote vertical concatenation of vectors. Thus, for $K=[W\mid H]$, we write $K(x,z)=Wx+Hz$. To follow the \emph{Evaluate} row, we need just two guarantees from the first four rows: each call returns a sparse syndrome, and it incurs at most $\rho^2Q$ discrepancies. We first explain why these guarantees suffice (\cref{sec:overview-majority}) and then how the gadget provides them (\cref{sec:overview-maps}).

\begin{figure}[H]
\centering
{\setlength{\fboxsep}{8pt}\colorbox{shade}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}\small
\raggedright
\renewcommand{\arraystretch}{1.08}\setlength{\aboverulesep}{2pt}\setlength{\belowrulesep}{2pt}\arrayrulecolor{black!30}
\begin{tabularx}{\linewidth}{@{}l@{\hspace{1em}}l@{\hspace{1.2em}}>{\raggedright\arraybackslash}X@{}}
\textbf{Gadget} & $G=\gadget{A}{C}{P}$ & One public $G$ serves all keys. $A$ acts on $x$, $C$ on the correction $z$. $P$ pads $\sigma$ with zeros.\\
\midrule[0.3pt]
\textbf{Key for $F$} & $[K\mid T]=[F\mid S]G+[E\mid 0]$ & Draw fresh uniform $S$ and a noise matrix $E$. Publish $K$ and keep $T=SP$ secret.\\
\midrule[0.3pt]
\textbf{Decompose} & $G(x,z,\sigma)=(x,0)$ & From $G,x$ alone, find $z,\sigma$ so that $\sigma$ is sparse and $(x,z)$ selects columns of low total error rate.\\
\midrule[0.3pt]
\textbf{Return} & $(Y,\sigma)=(K(x,z),\sigma)$ & Use $z$ once. Store $\sigma$ by its support.
\end{tabularx}
\par\smallskip{\centering$\displaystyle
\underbrace{Y+T\sigma}_{\text{predictions}}
=[K\mid T](x,z,\sigma)=[F\mid S]\,\underbrace{G(x,z,\sigma)}_{(x,0)}+E(x,z)
=\underbrace{Fx}_{\text{target}}+\underbrace{E(x,z)}_{\text{discrepancies}}.$\par}\smallskip
\begin{tabularx}{\linewidth}{@{}l@{\hspace{1.3em}}>{\raggedright\arraybackslash}X@{}}
\textbf{Encrypt $b$} & Use $F=0$ and $x=(r,0)$ for $3Q$ uniform bits $r$. Add $b\one_Q$ to $Y$.\\
\midrule[0.3pt]
\textbf{Evaluate} & All gates at a level share three keys. Apply NAND to corresponding predictions, then apply two voting layers. Form $x$ anew for each call.\\
\midrule[0.3pt]
\textbf{Decrypt} & Take $\Maj(Y+T\sigma)$ with the secret for the fresh or final state.
\end{tabularx}
\end{minipage}}}
\caption{One call and its uses. With overwhelming probability over setup, each key incurs at most $\rho^2Q$ discrepancies on every valid input, even for $3Q$ outputs. We omit the decryption flag.}
\label{fig:glance}
\end{figure}
\else
We summarize the scheme in \cref{fig:glance}. In the figure, parentheses denote vertical concatenation of vectors. Thus, for $K=[W\mid H]$, we write $K(x,z)=Wx+Hz$. Readers familiar with lattice-based FHE may find it helpful to look at the summary first. Others can return to it as we introduce the notation below.

\begin{figure}[H]
\centering
{\setlength{\fboxsep}{8pt}\colorbox{shade}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}\small
\raggedright
\renewcommand{\arraystretch}{1.1}\setlength{\aboverulesep}{2pt}\setlength{\belowrulesep}{3pt}\arrayrulecolor{black!30}
\begin{tabularx}{\linewidth}{@{}l@{\hspace{1.2em}}l@{\hspace{1.5em}}>{\raggedright\arraybackslash}X@{}}
\textbf{Gadget} & $G=\gadget{A}{C}{P}$ & $A$ and $C$ are built from random triples. $P$ pads with zeros.\\
\midrule[0.3pt]
\textbf{Keys} & $[\,K\mid T\,]=[\,F\mid S\,]\,G+[\,E\mid 0\,]$ & Draw fresh uniform $S$ and noise $E$. Publish $K$ and keep $T$ secret.\\
\midrule[0.3pt]
\textbf{Decomposition} & $G(x,z,\sigma)=(x,0)$ & Given $x$, find $z$ and a sparse $\sigma$ such that $(x,z)$ has low cost.\\
\midrule[0.3pt]
\textbf{Encryption} & $(Y,\sigma)=\big(K(x,z)+b\one_Q,\ \sigma\big)$ & Use $F=0$. To encrypt $b$, sample $3Q$ uniform bits $r$ and set $x=(r,0)$.\\
\midrule[0.3pt]
\textbf{Evaluation} & $x\mapsto\big(K(x,z),\ \sigma\big)$ & For NAND and each of the two voting layers, use the corresponding target $F$ and form the monomial vector $x$ anew.\\
\midrule[0.3pt]
\textbf{Decryption} & $\Maj(Y+T\sigma)$ & Use the secret $T$ for this ciphertext.
\end{tabularx}
\end{minipage}}}
\caption{An informal summary of the scheme. The notation is introduced in \cref{sec:overview-majority,sec:overview-maps,sec:overview-security}.}
\label{fig:glance}
\end{figure}
\fi

\subsection{Maintaining the Majority}\label{sec:overview-majority}

Why do we need to vote after NAND? Even with no discrepancies, two inputs with $\rho Q$ wrong predictions each could give rise to $2\rho Q$ wrong predictions. This happens, for instance, for two encryptions of one whose wrong predictions are in different positions (\cref{fig:errors}). The NAND step can introduce up to $\rho^2Q$ discrepancies, bringing the total to at most $(2\rho+\rho^2)Q$ errors. We have to bring this number back down to $\rho Q$ even though the votes themselves may introduce discrepancies.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=.57cm,y=.55cm]
\foreach \row/\lab in {0/{First input},1/{Second input},2/{NAND target}}{
 \node[anchor=east,font=\small] at (-.7,-\row) {\lab};
 \foreach \i in {0,...,12}{
 \pgfmathtruncatemacro{\bad}{(\i==3 && \row!=1)||(\i==9 && \row!=0)}
 \pgfmathtruncatemacro{\val}{(\row==2)?\bad:1-\bad}
 \ifnum\bad=1
 \node[draw=bad,fill=badfill,text=bad,minimum size=4.4mm,font=\bfseries] at (\i,-\row) {\val};
 \else
 \node[draw=black!25,minimum size=4.4mm] at (\i,-\row) {\val};
 \fi}
}
\node[anchor=west,font=\small,text=bad] at (13,0) {1 error};
\node[anchor=west,font=\small,text=bad] at (13,-1) {1 error};
\node[anchor=west,font=\small,text=bad] at (13,-2) {2 errors};
\end{tikzpicture}
\caption{The predictions of two ciphertexts that represent one, and the coordinatewise NAND of these predictions. The correct output is zero. Errors in different positions accumulate.}
\label{fig:errors}
\end{figure}

The majority of three bits has the same degree over the binary field as NAND:
\[
  \Maj_3(a,b,c)=ab+ac+bc.
\]
The same operation that evaluates NAND on individual predictions can therefore also take a vote. A \emph{voting layer} takes many votes in parallel, and its \emph{wiring} specifies the triple of positions read by each vote.

Suppose we choose a \emph{voting triple} by sampling three prediction indices independently and uniformly with replacement. For a fixed word with an $O(\rho)$ fraction of errors, the vote is then wrong with probability $O(\rho^2)$.

\paragraph{Why one voting layer is not enough.} The evaluator sees the syndrome and can use its support to decide how to reduce its weight. It cannot see which predictions are wrong, however, so it cannot choose the votes adaptively. Instead, we fix the voting triples when we generate the evaluation key, and a single choice must then work for \emph{every} admissible pattern of errors, including patterns that depend on the key.

Suppose the next gate can tolerate $e$ wrong positions, and fix any wiring of a single voting layer. Choose $e$ of its outputs, and mark two inputs to each of these votes as wrong. These $2e$ wrong inputs force $e$ wrong outputs, which already exhausts the allowance of the next gate.

\paragraph{Two voting layers.} For each of the $Q$ output positions, the first layer takes three votes on independently sampled voting triples, and the second layer takes the majority of these three votes. For a fixed pattern of input errors, in the absence of discrepancies, each final vote is wrong with probability $O(\rho^4)$ over the choice of wiring. Moreover, since the second layer groups the $3Q$ first-layer outputs into disjoint triples, each first-layer discrepancy can spoil at most one final vote. As we show in \cref{sec:correctness}, this fourth power suffices for a union bound over all admissible patterns, with room to spare for new errors.

Each arrow in \cref{fig:gate} uses its own key and returns a new state, so each voting layer is quadratic in the unpacked bits of its immediate input. In the Brakerski--Gentry--Vaikuntanathan (BGV) scheme~\cite{BGV12}, modulus switching controls the magnitude of the error. Here, voting plays the corresponding role, bringing the number of wrong predictions back within the next gate's allowance.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  box/.style={draw=black!50,rounded corners=2pt,inner sep=4pt,align=center,font=\small,minimum height=1.1cm},
  op/.style={-{Stealth[length=2mm]},thick,draw=pub},
  lab/.style={font=\scriptsize,align=center}]
\node[box,minimum width=2.4cm] (in) at (0,0) {Two inputs\\[1pt]$Q$ predictions each};
\node[box,minimum width=2.2cm] (a) at (3.9,0) {$Q$ predictions};
\node[box,minimum width=2.2cm] (b) at (8.1,0) {$3Q$ predictions};
\node[box,minimum width=2.2cm] (c) at (12.6,0) {$Q$ predictions};
\draw[op] (in) -- node[above,lab,text=pub]{NAND} (a);
\draw[op] (a) -- node[above,lab,text=pub]{first layer} (b);
\draw[op] (b) -- node[above,lab,text=pub]{second layer} (c);
\node[lab,below=2pt of in,text=bad] {$\le\rho Q$ errors each};
\node[lab,below=2pt of a,text=bad] {$\le(2\rho+\rho^2)Q$ errors};
\node[lab,below=2pt of c,text=bad] {$\le\rho Q$ errors};
\end{tikzpicture}
\caption{One gate. Each arrow is a public map that evaluates secret quadratic functions of the incoming predictions and produces a new ciphertext. The first voting layer takes $3Q$ votes on random triples of positions. The second takes $Q$ votes on consecutive disjoint triples of the first layer's outputs. Together, they bring the number of wrong predictions back to at most $\rho Q$, for every admissible pattern of errors.}
\label{fig:gate}
\end{figure}

\paragraph{Three kinds of majority.} The majority in Brakerski's experiment is a circuit on many encrypted bits, which our scheme evaluates like any other circuit of the prescribed depth. The decryptor takes a majority over the predictions of a \emph{single} ciphertext, while the evaluator only takes local votes on triples of predictions. Even when the circuit is itself a majority, the evaluator never computes the decryptor's majority.

\subsection{Maintaining Sparsity with a Binary Gadget}\label{sec:overview-maps}

How do we implement one arrow of \cref{fig:gate}? Given public inputs, we want a short state whose predictions agree in almost all positions with a list of secret quadratic polynomials of these inputs. The state must also be sparse: even a NAND with no discrepancies is of little use if its output is too heavy for the first voting layer.

\paragraph{One syndrome shared by many predictions.} Write $c=(Y,\sigma)$, omitting the bit that distinguishes fresh from evaluated ciphertexts. The \emph{tag} $Y$ has one bit per prediction. The \emph{syndrome} $\sigma$ is a sparse binary vector, stored by its support and shared by all predictions. For a secret matrix $T$, the predictions introduced in \cref{sec:overview-barrier} form the vector
\[
  Z_T(c)=Y+T\sigma.
\]
Thus $L_i(c)$ is the $i$-th coordinate of $Z_T(c)$, with the dependence on $T$ implicit. With our parameters, the support of $\sigma$ fits in $Q$ bits, and since all $Q$ predictions share the syndrome, a ciphertext takes only $O(Q)$ bits. We use this bound below to show that one key works for all admissible inputs at once.

Unpacking a ciphertext means recovering the full vector $\sigma$ from its support, and each prediction is a parity of the bits of the resulting \emph{expanded state} $(Y,\sigma)$.

As in \cref{sec:overview-glance}, we form the \emph{monomial vector} $x$ by listing the constant $1$, the bits of the expanded input states and their pairwise products, so that the targets can be written as $Fx$ for a secret matrix $F$. For NAND, for instance, we obtain the quadratic coefficients by multiplying coefficients of the two input predictions. Forming the monomial vector is the same step that precedes relinearization in lattice-based FHE~\cite{BV11}.

\paragraph{A first attempt.} Choose a public matrix $A$, a fresh secret $S$, and a matrix $E_A$ of noise bits, and publish
\[
  W=F+SA+E_A.
\]
On input $x$, the evaluator could return $(Wx,Ax)$. The predictions under $S$ are then
\[
  Wx+S(Ax)=Fx+E_Ax.
\]
Each prediction picks up $\wt(x)$ noise bits, so a low noise rate suffices for this step. The problem is the syndrome: even if every column of $A$ has just three ones, we can only bound $\wt(Ax)$ by $3\wt(x)$. Forming the monomial vector may already have squared the weight of the previous input, and we cannot keep squaring it.

\paragraph{Two ways to save one position.} Suppose the current syndrome $y$ has ones at positions $i$ and $j$, and a zero at position $k$. Why not simply erase position $i$? If we keep the tag, the word of predictions changes by the $i$-th column of $S$, so we save one position but flip about half of the predictions.

Now suppose we have the indicator vector $v$ of $\{i,j,k\}$, together with a noisy label $h=Sv+e$ consisting of one noisy parity for each row of $S$. Add $v$ to the syndrome and $h$ to the tag. Again we save exactly one position, since two ones disappear and one appears, but now
\[
  (Y+h)+S(y+v)=(Y+Sy)+e.
\]
The syndrome is still stored exactly, and only the predictions in the support of $e$ change. Linearity tells us how to update the tag, and approximate correctness lets us use a noisy label for the update.

A single suitable triple may not be available. Can we obtain the same saving by combining several triples, while keeping the total noise small?

\paragraph{A binary gadget.} To allow such combinations, we give the evaluator a matrix $C$ of correction columns, together with their noisy labels $H=SC+E_C$. Let $P$ append zeros to its input, so that $P\sigma=(\sigma,0)$. The evaluator looks for a correction $z$ and a low-weight residual $\sigma$ satisfying $Ax+Cz=P\sigma$, and the residual becomes the syndrome of the output ciphertext. It is convenient to keep the input $x$ in the same equation, so we let
\[
  G=\gadget{A}{C}{P},\qquad
  d_G(x)=\trivec{x}{z}{\sigma},\qquad
  G\,d_G(x)=\colvec{x}{0}.
\]
We call $G$ a \emph{binary gadget}, and $d_G(x)$ a decomposition of $x$. The evaluator finds $d_G(x)$ from $G$ and $x$ alone, before looking at any label.

To form a key for the target $F$, we add $F$ to the noisy input labels $SA+E_A$, obtaining $W=F+SA+E_A$ as in the first attempt, and keep the correction labels $H=SC+E_C$ unchanged. Writing $K=[W\mid H]$ and $E=[E_A\mid E_C]$, we can describe the key and the new secret $T=SP$ by a single identity:
\shadedeq{\;[\,K\mid T\,]=[\,F\mid S\,]\,G+[\,E\mid 0\,].\;}
The evaluator returns $(Wx+Hz,\sigma)$ without knowing $T$. Multiplying both sides by $d_G(x)$ gives the predictions
\[
  \underbrace{Wx+Hz}_{\text{new tag}}+T\sigma
  =Fx+\underbrace{E_Ax+E_Cz}_{\text{new discrepancies}}.
\]
The same decomposition must do three things. First, it must \emph{preserve the signal}: the top row of blocks keeps $x$ unchanged and the bottom row cancels the mask exactly, so every decomposition gives the same target $Fx$. Second, it must \emph{control the noise}. We call the sum of the error rates of the columns selected by $(x,z)$ the \emph{cost} of the decomposition. For fixed $G$ and $x$, this cost bounds the probability of a discrepancy in each prediction. Third, it must \emph{leave a state we can use again}. We use $z$ only once, to update the tag, but we carry $\sigma$ forward, so its support must be small enough for the next call.

\paragraph{Comparison with GSW.} The first two requirements are familiar from the gadget formulation of GSW~\cite{GSW13} given by Alperin-Sheriff and Peikert~\cite{AP14}. A ciphertext $\mathcal{C}$ of $\mu$ satisfies $s^\top\mathcal{C}=\mu s^\top G_q+e^\top$ modulo $q$, where $G_q$ is a fixed public gadget and $e$ is short. To multiply by a second ciphertext $U$, take a short decomposition $G_q^{-1}(U)$ with $G_qG_q^{-1}(U)=U$. Then
\[
  s^\top\mathcal{C}\,G_q^{-1}(U)
    =\underbrace{\mu s^\top U}_{\text{signal}}+
     \underbrace{e^\top G_q^{-1}(U)}_{\text{error}}\pmod q.
\]

The third requirement has no counterpart there. In GSW, every matrix of the right dimensions admits a short decomposition, including the product, whereas our guarantee applies only to $(x,0)$ with $x$ sparse. Consider the first voting layer after a NAND. If the syndrome returned by the NAND has $w$ ones, the pairwise products of its bits alone contribute $\binom{w}{2}$ ones to the layer's monomial vector. Without a bound on $w$, even a NAND with no discrepancies could leave the first voting layer outside our decomposition guarantee.

\paragraph{Two properties of the gadget.} The first property we require is \emph{sparse decomposition}: for every admissible input, we must efficiently find a decomposition of low cost with a sparse residual. The correction $z$ may be much heavier than $\sigma$, provided its labels are sufficiently reliable.

The random gadget must also provide \emph{hiding}: the noisy labels on $A$ must look uniform even given the noisy labels on $C$. In \cref{sec:residual}, we also show that, with our parameters, the two properties together make the map from encryption coins to the residual a collision-resistant hash.

We formalize both properties in \cref{sec:matrix} and show in \cref{sec:scheme} that they suffice for leveled FHE. A single gadget serves the entire scheme, with fresh secrets and errors for each key.

\paragraph{One key for all inputs.} The correction $z$ can depend on the input, but the same key must give few discrepancies for every admissible input. Fixing $G$ and one input fixes the selected columns independently of their noise bits, so the new discrepancies are independent across predictions. If the total error rate of the selected columns is $o(1)$, the probability that a fixed positive fraction of the $Q$ predictions disagree with their targets is $2^{-\omega(Q)}$. The monomial vector can be long, but it comes from only $O(Q)$ stored bits, so a union bound over $2^{O(Q)}$ inputs gives accuracy for all inputs at once. Sparsity of the residual thus matters twice: it keeps the weight of the next input small, and it lets us store the residual in few bits, making the union bound possible.

\subsection{Encryption and Security}\label{sec:overview-security}

Encryption uses a key with target zero. To encrypt $b$, sample $3Q$ random bits $r$ and decompose the padded coins $(r,0)$, obtaining a correction $z(r)$ and a residual $\sigma(r)$. Compute the tag as before and add $b$ to every bit, so that most predictions equal $b$.

If every gate restores agreement, why do we fix the depth at setup? Our security proof relies on each target depending only on earlier secrets. In particular, the NAND target at each new level uses the secret for the preceding level's output. At setup, we therefore generate three fresh keys for each of the $D$ levels in order, and all gates at a level share its three keys.

The proof uses the hiding property of the gadget to replace the input blocks $W$ of all keys by uniform bits, in reverse order of generation. Once the later keys have uniform input blocks, we can simulate them without knowing their targets, which may depend on the current secret.

In the final hybrid, the tag before adding $b$ is $\Wcoins r+g(r)$, where the correction labels contribute $g(r)=Hz(r)$. The first $3Q$ columns of $W$ in the encryption key form a uniform $Q\times 3Q$ matrix $\Wcoins$, independent of $g(r)$ and $\sigma(r)$, and this gives a universal hash. The residual $\sigma(r)$ takes at most $Q$ bits to store. Even given this residual, $r$ retains enough randomness to make the tag statistically close to uniform. Adding $b$ to every tag bit therefore hides the message.

This completes the construction of leveled FHE from a binary gadget: sparse decomposition keeps each gate's output accurate and sparse, and hiding gives security. Can random triples provide both properties with the parameters we need?

\subsection{Building the Gadget from Random Triples}\label{sec:overview-triples}

We begin with sparse decomposition. Since forming all pairwise products can give an input of weight about $Q^2$, we have to leave a residual whose support fits in $Q$ bits, while keeping the total error rate of the selected columns $o(1)$. We start with a single dimension $N$ and a single copy of the random triples, explain why we need several dimensions, and then return to the combinatorial question of how to save even one position.

\paragraph{Where sparsity helps.} An input of weight $w$ selects $w$ noisy input labels per prediction, whatever the density of $A$. Density matters only when we try to reduce the weight of $Ax$. Since each input column is a triple, the starting weight is at most $3w$, and the correction columns are triples as well.

Given a syndrome $y$, we want to reduce its Hamming weight by adding a small number of correction columns. We call this task \emph{routing}, after the paths of triples that we use to perform these corrections. We show in \cref{sec:routing} that whenever the weight exceeds a threshold of order $N^{1/5}$, a sum of $O(\log N)$ correction columns saves at least one position. Repeating this step gives
\[
  \wt(z)=O(w\log N)\qquad\text{and}\qquad\wt(Ax+Cz)=O(N^{1/5}).
\]
The first bound controls the discrepancies we incur now, and the second controls how many positions we must process next. Both bounds hold for every input to the same gadget.\footnote{With dense columns, the two bounds cannot hold simultaneously. Given $C$, writing even one independent uniform $N$-bit column as $Cz+r$ with $\wt(z),\wt(r)=\Otilde(N^{1/5})$ would describe it in $o(N)$ bits, which happens with negligible probability.}

\paragraph{Why several dimensions.} Choosing the dimension involves a tradeoff. A large dimension lets us afford many noisy labels, since the noise rate is lower, while a small dimension leaves a light residual, since the threshold for saving a position is lower. Ignoring logarithmic factors, a gate starts with expanded inputs of weight about $n^{1/5}$, so the monomial vector can have weight $n^{2/5}$. To afford this many labels, we start at dimension about $n^2$. At this dimension, however, the threshold is itself about $n^{2/5}$, so we have not yet undone the growth caused by multiplication.

We therefore apply the same procedure at a sequence of smaller dimensions (\cref{fig:dimensions}). Why not move directly from dimension $n^2$ to $n$? The smaller gadget would then have to accept a residual of weight up to $n^{2/5}$, while its noise rate allows only about $n^{1/5}$ terms. Halving the dimension at each step instead keeps successive thresholds within a constant factor. The polylogarithmic slack in the noise rate pays for the corrections, the parallel copies, and the sum over dimensions.

Write $G_i$ for the gadget at dimension $N_i=2^i n$, for $i=0,\ldots,J$. We start with $G_J$ and work down to $G_0$.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 box/.style={draw=pub,fill=pubfill,rounded corners=2pt,inner sep=5pt,minimum width=1.6cm,align=center},
 walk/.style={-{Stealth[length=2mm]},thick,draw=pub},
 every node/.style={font=\small}]
\node[box] (h) at (0,0) {$G_J$};
\node[box] (u) at (3.4,0) {$G_{J-1}$};
\node (dots) at (5.9,0) {$\cdots$};
\node[box] (v) at (8.3,0) {$G_1$};
\node[box] (l) at (11.7,0) {$G_0$};
\draw[walk] (-1.9,0) -- node[above]{$x_J$} (h);
\draw[walk] (h) -- node[above]{$u_J$} (u);
\draw[walk] (u) -- (dots);
\draw[walk] (dots) -- (v);
\draw[walk] (v) -- node[above]{$u_1$} (l);
\draw[walk] (l) -- node[above]{$\sigma$} (13.7,0);
\draw[walk] (11.7,1.18) -- node[right]{$a$} (l);
\node[below=4pt of h] {$N_J$};
\node[below=4pt of u] {$N_J/2$};
\node[below=4pt of v] {$2n$};
\node[below=4pt of l] {$n$};
\end{tikzpicture}
\caption{Inside one arrow of \cref{fig:gate}. Split $x=(a,x_J)$ after the first $3Q$ coordinates. The largest gadget $G_J$ receives $x_J$. Each $G_i$ with $i>0$ passes its residual $u_i$ to $G_{i-1}$, and $G_0$ also receives $a$. For encryption $x=(r,0)$, so only $G_0$ is needed.}
\label{fig:dimensions}
\end{figure}

\paragraph{Passing a residual by key switching.} Suppose the key at the higher dimension, for the target $F$, returns $(Y_H,u)$ on input $x$. Its predictions under the new secret $T_H$ satisfy
\[
  Y_H+T_Hu=Fx+\delta_H,
\]
where $\delta_H$ marks the discrepancies. The residual $u$ is still too heavy, so we keep the tag $Y_H$ and look for a way to represent $T_Hu$ using a lighter residual.

We already know how to do this: at setup, we generate a key at the lower dimension whose target is $T_H$ itself. The evaluator applies it to $u$, and obtains $(Y_L,\sigma)$ with
\[
  Y_L+T_L\sigma=T_Hu+\delta_L.
\]
The evaluator adds the two tags and keeps $\sigma$. Over the binary field, the term $T_Hu$ cancels:
\[
  (Y_H+Y_L)+T_L\sigma=Fx+\delta_H+\delta_L.
\]
The discrepancies of the two steps add up, and only the final residual travels with the tag. This is a binary analogue of key switching in lattice-based FHE~\cite{BGV12}. Together, the two keys form a key for a single combined gadget (\cref{thm:composition}). The columns that pass the residual $u$ from the higher gadget to the lower one serve as correction columns in the combined gadget, and we call them \emph{link columns}.

Does the combined gadget still hide the input labels? The labels of the link columns are the noisy input labels of the lower gadget shifted by $T_H$. We first apply the hiding property at the lower dimension, so that the labels of the link columns become uniform and reveal nothing about $T_H$. We can then apply the hiding property at the higher dimension to replace its input labels. Finally, we reverse the first step to restore the genuine labels of the link columns. So the hiding property survives composition (\cref{thm:composition}).

\paragraph{Why two paths.} We return to the routing step at a single dimension. In \cref{sec:overview-maps}, we saved one position using a triple that met the support twice, but for a fixed support near the threshold, we are unlikely to find even one such triple. We look instead for a short sum of triples with the same effect. Think of a triple that meets the support once as a vertex, whose two other positions are its \emph{ports}. A triple that connects a port of one vertex to a port of another serves as an arc. Along a path, the internal ports cancel in pairs.

Suppose the $v$ vertices of a path meet the support in distinct positions. Then the sum along the path clears $v$ positions of the support, while the arcs add at most $v-1$ new positions and the two end ports remain exposed. Closing the ports with one more triple could use up the entire saving. With two paths, however, we can close all four ports at the cost of just one new position, as shown in \cref{fig:paths}, so that together the two paths save at least one position. \Cref{sec:routing} shows how to find such paths for every support.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  vertex/.style={circle,minimum size=7.8mm,inner sep=0pt,draw=pub,fill=pubfill},
  side/.style={draw=pub,fill=pubfill,rounded corners=2pt,align=center,inner sep=5pt},
  arcstep/.style={-{Stealth[length=2mm]},thick,draw=pub},
  helper/.style={font=\small,text=bad}]
\node[vertex] (a1) at (-3,1.27) {$\alpha_1$};
\node[vertex] (a2) at (0,1.27) {$\alpha_2$};
\node[vertex] (a3) at (3,1.27) {$\alpha_3$};
\node[vertex] (a4) at (-3,-1.27) {$\alpha_4$};
\node[vertex] (a5) at (3,-1.27) {$\alpha_5$};
\draw[arcstep] (a1) -- node[above,helper] {$w_1$} (a2);
\draw[arcstep] (a2) -- node[above,helper] {$w_2$} (a3);
\draw[arcstep] (a4) -- node[below,helper] {$w_3$} (a5);
\node[side] (left) at (-5.55,0) {Left triple\\$(a,a',g)$};
\node[side] (right) at (5.55,0) {Right triple\\$(b,b',g')$};
\node[side] (bridge) at (0,0) {Bridge $(g,g',{\color{bad}w_4})$};
\draw[pub] (left.north) |- node[pos=.75,above] {$a$} (a1.west)
      (left.south) |- node[pos=.75,below] {$a'$} (a4.west)
      (right.north) |- node[pos=.75,above] {$b$} (a3.east)
      (right.south) |- node[pos=.75,below] {$b'$} (a5.east);
\draw[pub] (left.east) -- node[above]{$g$} (bridge.west)
      (right.west) -- node[above]{$g'$} (bridge.east);
\end{tikzpicture}
\caption{Two paths save one position. Each circle represents a triple with an active coordinate $\alpha_i$ and two ports. Each arrow connects two ports and contributes a helper $w_j$. The side triples close the four exposed ports, and the bridge cancels $g,g'$. In the sum, five distinct active coordinates are cleared and at most four helpers are added.}
\label{fig:paths}
\end{figure}

\subsection{From Search Sparse LPN to Hiding}\label{sec:overview-hiding}

Routing tells us how to use the correction columns. Can we publish their noisy labels and still hide the input labels? Since hiding survives composition, it suffices to answer this question at a single dimension, and this is the only place where we use the search sparse LPN assumption.

Adapting an argument of Applebaum, Barak, and Wigderson~\cite{ABW10}, we show that, given the triples and all but one of the noisy labels of a suitable sample, no efficient predictor can guess the missing label with probability better than $1-\delta$, for a constant $\delta>0$.

This bound still allows a constant advantage over random guessing, so to amplify the uncertainty, we use $t=\omega(\log n)$ independent copies of the triples. Every copy receives the same input $x$, so we always select corresponding input labels together and can publish just their XOR. Each copy has its own syndrome and may need a different correction $z$, so we keep the correction labels separate. An XOR lemma then lets us replace the input labels by uniform bits, one at a time (\cref{sec:privacy}).

Composing these gadgets gives sparse decomposition and hiding with the parameters needed for leveled FHE (\cref{thm:realization}). \Cref{tab:lattice} summarizes the parallels with lattice-based FHE.
\begin{table}[H]
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.22\linewidth}*{2}{>{\raggedright\arraybackslash}X}@{}}
\toprule
 & \textbf{Lattice-based FHE} & \textbf{This scheme}\\
\midrule
Decoding & Round to the nearer of $0$ and $\Delta$ modulo $q$ (GSW) & Take a majority to round to the nearer of $0^Q$ and $1^Q$\\
\addlinespace[3pt]
Error management & Switch moduli (BGV) or choose $q$ to accommodate error growth (GSW) & Use two voting layers to restore agreement after each NAND\\
\addlinespace[3pt]
Gadget decomposition & Short decomposition of any matrix of the right dimensions (GSW) & Low-cost decomposition of sparse inputs with a sparse residual\\
\addlinespace[3pt]
Key switching & Change the secret under which a ciphertext decrypts (BGV) & Re-encode the residual term $T_Hu$ under a lower-dimensional secret $T_L$\\
\bottomrule
\end{tabularx}
\caption{Parallels with BGV~\cite{BGV12} and the gadget formulation of GSW~\cite{GSW13,AP14}.}
\label{tab:lattice}
\end{table}

\section{Preliminaries}\label{sec:prelims}

\paragraph{Notation.} We write $n$ for the security parameter and $[k]=\{1,\ldots,k\}$. We work over $\F$. Vectors are columns unless specified otherwise. We write $(x,z)$ for vertical concatenation of column vectors and $[\,\cdot\mid\cdot\,]$ for horizontal concatenation. We use $\one_k$ for the all-one vector of length $k$, $\wt$ for Hamming weight, $\ip{\cdot}{\cdot}$ for the inner product, and $\odot$ for coordinatewise multiplication. Logarithms are to base two, except for $\ln$. We write $u\asymp v$ when $u=\Theta(v)$, and $\Otilde$ suppresses polylogarithmic factors. Subscripts on asymptotic notation indicate the parameters on which the implicit constants may depend.

We write $\negl$ for a negligible function, $\TV$ for statistical distance, and $\capprox$ for computational indistinguishability against polynomial-size circuits. Circuits may use fresh random coins. For classical nonuniform reductions we can fix these coins by averaging separately at each dimension.

\subsection{Sparse LPN}\label{sec:assumption}

At dimension $N$ we take $q(N)$ samples. Choose a uniform secret $s\in\F^N$. Form a matrix $A\in\F^{N\times q(N)}$ by sampling each column independently as the indicator vector of a uniformly random three-element subset of $[N]$. The label of a column $a$ is $\ip{s}{a}$, flipped independently with probability $\tau_N$. We use
\begin{equation}\label{eq:tau}
  q(N)=\lceil N^{7/5}\rceil,\qquad
  \tau_N\asymp\frac{N^{-1/5}}{(\log N)^4\log\log N}.
\end{equation}
For definiteness, we use the efficiently samplable rate
\[
  \tau_N=2^{-\lceil\log(N^{1/5}(\log N)^4\log\log N)\rceil}.
\]

\begin{assumption}[Search sparse LPN]\label{ass:search}
Let $e\in\F^{q(N)}$ consist of independent Bernoulli errors with mean $\tau_N$. For every polynomial-size circuit family $\mathcal{A}$ and all sufficiently large $N$,
\[
  \Pr\big[\mathcal{A}_N(A,\ s^\top A+e^\top)=s\big]\le 2/3.
\]
\end{assumption}

The proofs work with any fixed success bound strictly below one.

\subsection{Leveled Fully Homomorphic Encryption}\label{sec:def-fhe}

\begin{definition}[Leveled FHE]\label{def:fhe}
Fix a polynomial depth bound $D=D(n)\ge 1$ for circuits of fan-in-two NAND gates and constants. A public-key leveled FHE scheme for bits consists of four algorithms.
\begin{itemize}[itemsep=2pt,topsep=5pt]
\item $\Setup(1^n,1^D)$ is randomized. It outputs a public encryption key $\pk$, a public evaluation key $\ek$, and a secret key $\sk$.
\item $\Enc(\pk,b)$ is randomized. It outputs a ciphertext for a bit $b$.
\item $\Eval(\ek,\mathcal C,\mathbf{c})$ takes a circuit $\mathcal C$ of depth at most $D$ and a tuple $\mathbf{c}$ of fresh ciphertexts, and outputs one ciphertext per output bit of $\mathcal C$.
\item $\Dec(\sk,c)$ outputs a bit.
\end{itemize}
All four algorithms run in polynomial time, and $\Eval$ and $\Dec$ are deterministic. We require the following properties.
\begin{itemize}[itemsep=2pt,topsep=5pt]
\item \emph{Correctness.} With overwhelming probability over $\Setup$, for every circuit $\mathcal C$ of depth at most $D$, every input $x$, and every choice of coins for the bitwise encryption $\mathbf{c}$ of $x$, we have
\[
  \Dec(\sk,\mathbf{c})=x\qquad\text{and}\qquad\Dec(\sk,\Eval(\ek,\mathcal C,\mathbf{c}))=\mathcal C(x),
\]
where $\Dec$ is applied to each ciphertext.
\item \emph{Compactness.} The length of each output ciphertext of $\Eval$, and the running time of $\Dec$ on it, are bounded by a fixed polynomial in $n$, independent of $D$ and of the size of $\mathcal C$.
\item \emph{IND-CPA security.} Consider an adversary that receives $(\pk,\ek)$, chooses two bits $b_0,b_1$, and then receives $\Enc(\pk,b_\beta)$ for a uniform $\beta\in\{0,1\}$. Every polynomial-size adversary guesses $\beta$ with probability at most $1/2+\negl(n)$.
\end{itemize}
\end{definition}

Our correctness requirement is strong. A single key must work for all admissible circuits and inputs at once, including those chosen after seeing the keys. Security for messages of polynomial length follows from security for one bit by a standard hybrid argument.

\subsection{Binary Gadgets}\label{sec:matrix}

A binary gadget has three groups of columns. A decomposition uses the first to specify the input, the second to correct its syndrome, and the third to record the residual. Only the first two groups carry public labels. We write
\begin{equation}\label{eq:gadget}
       G=\gadget{A}{C}{P},\qquad M=[A\mid C],
       \qquad P\sigma=(\sigma,0).
\end{equation}
Here $A\in\F^{m\times p}$, $C\in\F^{m\times h}$, and $P$ embeds $\F^k$ into the first $k$ coordinates of $\F^m$. Thus $G$ has $p+m$ rows and $p+h+k$ columns. We refer to the first $p$ columns of $M$ as input columns and the other $h$ as correction columns.

For each column $j$ of $M$ there is a public error rate $\theta_j$. A noise row $e=[e_A\mid e_C]\in\F^{1\times(p+h)}$ consists of independent bits with these rates. The \emph{cost} of a choice of coefficients $(x,z)$ is
\[
           \cost_G(x,z)=\sum_{j:(x,z)_j=1}\theta_j .
\]
This bounds the probability that the selected errors have odd parity. At a common rate $\tau$, the cost is $\tau(\wt(x)+\wt(z))$. The residual $\sigma$ is accounted for separately.

\begin{definition}[Binary gadget family]\label{def:gadget}
A binary gadget family comes with two efficient samplers, one for $G$ and one for a noise row given $G$. We include the rates and the public layout in the description of $G$. The dimensions are polynomially bounded in $n$ and given to the samplers as public parameters. We use two properties.
\begin{enumerate}[(i),itemsep=4pt]
\item \textbf{Sparse decomposition} with bounds $(w,B,\varepsilon)$. With overwhelming probability over $G$, simultaneously for every $x\in\F^p$ of weight at most $w$, a deterministic polynomial-time algorithm on $(G,x)$ returns a vector
\begin{equation}\label{eq:decomposition}
 d_G(x)=\trivec{x}{z}{\sigma},\qquad
 Gd_G(x)=\colvec{x}{0},\qquad
 \wt(\sigma)\le B,\qquad \cost_G(x,z)\le\varepsilon .
\end{equation}
The algorithm uses no labels. The lower block of the equation says $Ax+Cz=P\sigma$.
\item \textbf{Hiding.} Let $s\in\F^{1\times m}$ and $U\in\F^{1\times p}$ be independent uniform rows. Given $G$, sample a fresh noise row $e$. Then
\begin{equation}\label{eq:decision}
       (G,sA+e_A,sC+e_C)\ \capprox\ (G,U,sC+e_C).
\end{equation}
Thus the input labels look uniform in the presence of the genuine correction labels. The row $sP$ is secret.
\end{enumerate}
\end{definition}

\paragraph{Parameters for FHE.}
For FHE all dimensions are efficiently computable from $n$. Fix an odd $Q=\omega(\log n)$ and a residual length $1\le k\le m$. We use
\begin{equation}\label{eq:interface}
 B=\left\lfloor\frac{Q}{\lceil\log(k+1)\rceil}\right\rfloor,\quad
 \ell=3Q+2k,\quad p=1+\ell+\binom{\ell}{2},\quad
 w=16Q^2,\quad \varepsilon=o(1).
\end{equation}
The $k$-bit residual has at most $B$ ones, so its support fits in $Q$ bits. The expanded input states fit in $\ell$ bits, and $p$ is the length of the vector of all multilinear monomials of degree at most two in these bits. None of the parameters depends on the circuit depth. Individual gadgets used in the construction of $G$ will have their own bounds.

\section{Leveled FHE from Binary Gadgets}\label{sec:scheme}

\begin{theorem}[From a binary gadget to leveled FHE]\label{thm:generic}
Suppose a binary gadget family satisfies sparse decomposition and hiding as in \cref{def:gadget}, with the parameters of~\eqref{eq:interface}. Then \cref{cons:fhe} is a compact, IND-CPA secure public-key leveled FHE scheme in the sense of \cref{def:fhe}. A ciphertext has at most $2Q+1$ bits. One sample of $G$ suffices for all levels.
\end{theorem}

\subsection{The Scheme}\label{sec:construction}

A \emph{state} $c=(Y,\sigma)$ consists of a tag $Y\in\F^R$ and a syndrome $\sigma\in\F^k$ of weight at most $B$. We store $\sigma$ by listing its nonzero positions in increasing order and padding with zeros to $B$ entries, each of $\lceil\log(k+1)\rceil$ bits. In the \emph{expanded state}, we write out all $k$ bits of $\sigma$. The secret $T\in\F^{R\times k}$ assigns to $c$ the predictions
\begin{equation}\label{eq:predictions}
   Z_T(c)=Y+T\sigma .
\end{equation}
An ordinary ciphertext $\mathrm{ct}=(a,c)$ consists of a flag $a$ identifying the decryption key and a state $c$ with $R=Q$. We use $R=3Q$ only within a gate.

\paragraph{Generating a key.}
Given $F\in\F^{R\times p}$, the algorithm $\Key_G[F]$ draws a fresh uniform matrix $S\in\F^{R\times m}$ and $R$ independent noise rows to form $E=[E_A\mid E_C]$. It returns a public key $K$ and a secret $T$, defined by
\begin{equation}\label{eq:matrixkey}
  [\,K\mid T\,]=[\,F\mid S\,]G+[\,E\mid 0\,].
\end{equation}
Explicitly, $K=[W\mid H]$ consists of the input block $W=F+SA+E_A$ and the correction labels $H=SC+E_C$. The last $k$ columns $T=SP$ are kept secret. The gadget is common to all keys. The matrices $S,E$ are sampled independently on each call.

\paragraph{Applying a key.}
On input $x$, compute $d_G(x)=(x,z,\sigma)$ and return
\begin{equation}\label{eq:apply}
       \Apply_G(K,x)=(Wx+Hz,\sigma).
\end{equation}
If decomposition fails or returns an invalid residual, set $z=0$ and $\sigma=0$ and use the same formula. Whenever~\eqref{eq:decomposition} holds, the predictions are
\begin{equation}\label{eq:identity}
  Z_T(\Apply_G(K,x))=[\,K\mid T\,]d_G(x)
              =[\,F\mid S\,]\colvec{x}{0}+E\colvec{x}{z}
              =Fx+E\colvec{x}{z}.
\end{equation}
The first term is the exact target. The second records the discrepancies due to label noise.

\paragraph{Specifying a gate.}
NAND takes two ordinary states and a voting layer takes one state. Concatenate their expansions in order and pad with zeros to form $v\in\F^\ell$. Write
\[
  \phi(v)=\big(1,(v_i)_{i\in[\ell]},(v_iv_j)_{i<j}\big).
\]
\emph{At setup,} let $f$ be a vector of polynomials of degree at most two in the expanded input bits. Write $F$ for its coefficient matrix in the order given by the monomial vector $\phi(v)$, using $v_i^2=v_i$. For two input states this gives $f(c,c')=F\phi(v)$. We write
\[
   \Key_G[f]:=\Key_G[F].
\]

\emph{During evaluation,} we form $v$ from the two input states $c,c'$ as above and write
\[
   K[c,c']:=\Apply_G(K,\phi(v)).
\]
Here $K[c,c']$ denotes the entire output state, including its syndrome. The matrix product $K(x,z)$ with $x=\phi(v)$ gives the tag. For a single input state $c$, we define $K[c]$ analogously.

At level $j$, the first voting layer $V_j:\F^Q\to\F^{3Q}$ takes $3Q$ votes. Its wiring consists of $3Q$ voting triples, with all indices sampled independently and uniformly from $[Q]$ with replacement at setup. The second voting layer $V^\ast:\F^{3Q}\to\F^Q$ takes votes on consecutive disjoint triples of first-layer outputs. Both layers are quadratic since $\Maj_3(a,b,c)=ab+ac+bc$.

The evaluator uses $K_{j,1}$ for NAND, $K_{j,2}$ for the first voting layer and $K_{j,3}$ for the second. We write $T_{j,1}$ and $T_{j,2}$ for the intermediate secrets and $T_j$ for the secret under which the output of level $j$ is represented.

\begin{construction}[Public-key leveled FHE]\label{cons:fhe}
\leavevmode
\begin{description}[leftmargin=0pt,itemsep=6pt,topsep=4pt]
\item[$\Setup(1^n,1^D)$.]
Sample one $G$ and independent wirings for $V_1,\ldots,V_D$. Generate $(\Kenc,T_0)\gets\Key_G[0]$ with $Q$ rows. At each level $j=1,\ldots,D$, in order, generate
\begin{align*}
(K_{j,1},T_{j,1})&\gets\Key_G\big[(c,c')\mapsto\one_Q+
                        Z_{T_{j-1}}(c)\odot Z_{T_{j-1}}(c')\big],\\
(K_{j,2},T_{j,2})&\gets\Key_G\big[c\mapsto V_j(Z_{T_{j,1}}(c))\big],\\
(K_{j,3},T_j)&\gets\Key_G\big[c\mapsto V^\ast(Z_{T_{j,2}}(c))\big].
\end{align*}
Set $\pk=(G,\Kenc)$, $\ek=(G,(K_{j,1},K_{j,2},K_{j,3})_{j\in[D]})$ and $\sk=(T_0,T_D)$.

\item[$\Enc(\pk,b)$.]
Sample $r\getsr\F^{3Q}$ uniformly and let $(Y,\sigma)=\Apply_G(\Kenc,(r,0))$, padding the coins to $p$ bits. Output
\[
                 \big(0,(Y+b\one_Q,\sigma)\big).
\]

\item[$\Eval(\ek,\mathcal C,\mathbf c)$.]
At level zero, use the states of the fresh ciphertexts in $\mathbf c$. For each NAND gate of $\mathcal C$ at level $j$ on states $c,c'$ from level $j-1$, compute the state
\[
                    K_{j,3}\Big[K_{j,2}\big[K_{j,1}[c,c']\big]\Big].
\]
Reuse the same three keys throughout a level. Represent a constant $b$ by $(b\one_Q,0)$. To carry a wire forward by one level, complement its tag and apply NAND with the constant one. Use these identity gates to align inputs and bring all outputs to level $D$. Return $(1,c)$ for each output state $c$.

\item[$\Dec(\sk,(a,c))$.]
Return the majority of $Z_{T_0}(c)$ for $a=0$ and of $Z_{T_D}(c)$ for $a=1$. Return zero on malformed inputs.
\end{description}
\end{construction}

\subsection{Correctness}\label{sec:correctness}

For a single call, we count discrepancies from its target. For an entire gate, we count predictions that disagree with the plaintext bit. Throughout, a valid input means a padded string of encryption coins or the monomial vector of states of the prescribed sizes. There is no requirement that the states were produced by the scheme.

\begin{lemma}[Simultaneous accuracy]\label{lem:accuracy}
For any constant $\eta>0$, with overwhelming probability over setup, every application of~\eqref{eq:apply} in \cref{cons:fhe} satisfies
\[
         \wt\big(Z_T(\Apply_G(K,x))+Fx\big)\le\eta Q
\]
on every valid input to that operation. This holds also for the first voting layer, which has $3Q$ outputs.
\end{lemma}

\begin{proof}
Fix a $G$ on which~\eqref{eq:decomposition} holds simultaneously. For the encryption key the input weight is at most $3Q$. For a gate the expanded input $v$ contains at most $3Q$ tag bits and at most $2B$ nonzero syndrome bits. Hence
\[
 \wt(\phi(v))\le 1+5Q+\binom{5Q}{2}\le 16Q^2.
\]
Every required input therefore admits the promised decomposition. Its residual has weight at most $B$, so the returned state can be used to form a valid monomial vector for the next operation. Fix one such call and input. The vector $(x,z)$ is determined by this input and $G$ alone. By~\eqref{eq:identity}, discrepancies in different rows are independent, each with probability at most $\cost_G(x,z)\le\varepsilon$.

For a fixed key there are at most $2^{4Q}$ possible inputs in their stored form. Indeed, encryption has $3Q$ random bits, two ordinary states occupy at most $4Q$ bits together, and the state returned by the first voting layer occupies at most $4Q$ bits. A binomial tail bound over at most $3Q$ rows and a union bound over these inputs give failure probability at most
\begin{equation}\label{eq:tail}
   2^{4Q}\left(\frac{3\eul\varepsilon}{\eta}\right)^{\eta Q}
      =\exp(-\omega(Q)).
\end{equation}
The number of sparse vectors of length $p$ could be much larger. We only need accuracy on the images of the stored inputs. The bound is independent of the target and is negligible since $Q=\omega(\log n)$. Now take a union bound over the $3D+1$ keys and include the probability of a bad $G$.
\end{proof}

Fix a sufficiently small constant $\rho>0$. A state $c$ with $R=Q$ \emph{represents} $b$ under $T$, written $c\sim_T b$, if at most $\rho Q$ of its predictions are wrong. Equivalently,
\begin{equation}\label{eq:represents}
  \wt\big(Z_T(c)+b\one_Q\big)\le\rho Q.
\end{equation}
We apply \cref{lem:accuracy} with $\eta=\rho^2$. The main step is to show that a single choice of wiring for $V_j$ corrects every admissible pattern of errors at level $j$.

\begin{proposition}[Gate invariant]\label{prop:gate}
Except with negligible probability over setup, the following holds at each level $j$. For all states $c\sim_{T_{j-1}}b$ and $c'\sim_{T_{j-1}}b'$, the output state of the gate represents $\NAND(b,b')$ under $T_j$.
\end{proposition}

\begin{proof}
We first identify a property of the wiring that suffices whenever all three keys satisfy the bound in \cref{lem:accuracy}. The two inputs contribute at most $\rho Q$ wrong predictions each, and the NAND operation introduces at most $\rho^2Q$ discrepancies. Let
\[
  \rho_{\mathrm{in}}=2\rho+\rho^2,\qquad\rho_{\mathrm{out}}=\rho-2\rho^2.
\]
It suffices that, in the absence of discrepancies, the two voting layers map every set of at most $\rho_{\mathrm{in}}Q$ wrong positions to at most $\rho_{\mathrm{out}}Q$ wrong positions. Indeed, the first voting layer introduces at most $\rho^2Q$ discrepancies in total. Since the second layer uses disjoint triples, each such discrepancy can affect at most one final vote. The second voting layer introduces at most another $\rho^2Q$ discrepancies. Together this gives at most $\rho_{\mathrm{out}}Q+2\rho^2Q=\rho Q$ wrong predictions.

Let $\mathcal{B}$ be the family of subsets of $[Q]$ of size at most $\rho_{\mathrm{in}}Q$. Fix $\mathcal{E}\in\mathcal{B}$. Over the original choice of the wiring, a vote in the first layer is wrong with probability at most $3\rho_{\mathrm{in}}^2$, since at least two of its three sampled positions must lie in $\mathcal{E}$. A final vote combines three independent votes from the first layer, so it is wrong with probability at most $3(3\rho_{\mathrm{in}}^2)^2=27\rho_{\mathrm{in}}^4$. Different final votes use disjoint triples of first-layer outputs, so they are independent for a fixed $\mathcal{E}$. Complementing all predictions complements every vote, so the same analysis applies to both values of the plaintext.

By a tail bound for the binomial distribution and a union bound over $\mathcal{E}$,
\begin{equation}\label{eq:wiring}
  \Pr\big[\exists\,\mathcal{E}\in\mathcal{B}\text{ with more than }\rho_{\mathrm{out}}Q\text{ wrong final votes}\big]
  \le\underbrace{\big(\eul/\rho_{\mathrm{in}}\big)^{\rho_{\mathrm{in}}Q}}_{\text{number of sets}}\cdot
  \underbrace{\big(27\eul\rho_{\mathrm{in}}^4/\rho_{\mathrm{out}}\big)^{\rho_{\mathrm{out}}Q}}_{\text{tail for one set}}.
\end{equation}
The leading terms show why two voting layers suffice. As $\rho\to0$, the natural logarithm of the first factor is $(2+o(1))\rho Q\ln(1/\rho)$. Since $\rho_{\mathrm{in}}^4/\rho_{\mathrm{out}}=\Theta(\rho^3)$, the natural logarithm of the second factor is $-(3+o(1))\rho Q\ln(1/\rho)$. Hence, for every sufficiently small constant $\rho$, the probability in~\eqref{eq:wiring} is $\exp(-\Omega(Q))$. This is negligible since $Q=\omega(\log n)$.

On the complementary event, the wiring corrects every $\mathcal{E}\in\mathcal{B}$, including sets that depend on the public keys. Taking a union bound over all levels and including the failure probability from \cref{lem:accuracy} proves the proposition.
\end{proof}

\paragraph{From gates to circuits.}
The encryption target is zero. Adding $b\one_Q$ to the tag shifts all predictions by $b$, so \cref{lem:accuracy} implies that every fresh encryption of $b$ represents $b$. Constants are exact, and complementing a tag complements every prediction. Hence the identity gates are correct as well. On the simultaneous accuracy and wiring events, induction on the levels and $\rho<1/2$ prove correctness for all circuits, inputs, and encryption coins.

\begin{remark}[Decryption as a majority of parities]
To unpack the full ciphertext $\mathrm{ct}=(a,c)$, first expand the state $c$ and then use the flag $a$ to form $((1-a)c,ac)$, mapping malformed inputs to zero. Then the $i$-th prediction is the parity
$Z_{T_0}((1-a)c)_i+Z_{T_D}(ac)_i$. Decryption takes the majority of these parities.
\end{remark}

\subsection{Security and Compactness}\label{sec:security}

We prove IND-CPA security in two steps. First we replace the input blocks $W$ of all keys by uniform matrices using~\eqref{eq:decision}. The resulting encryption key itself provides a random hash function.

\paragraph{Replacing the input blocks.}
In reverse order of key generation, replace the $W$ block of each key by an independent uniform matrix, one row at a time. Leave the $H$ blocks unchanged. Consider a single replacement and let the hiding challenge be $(G,a,d)$. The reduction uses the supplied $G$ for the entire scheme, generates all earlier keys honestly and thus knows the secrets needed to compute the current target $F$. For row $i$ it sets
\[
                  W_{i,*}=F_{i,*}+a,\qquad H_{i,*}=d.
\]
In the real case this is exactly~\eqref{eq:matrixkey}. In the other case $W_{i,*}$ is uniform and independent of $H_{i,*}$ given $G$. The reduction samples all other rows itself, including fresh noise with the rates specified by $G$. In particular, it can generate the later keys without knowing the secret for the challenged row. Their $W$ blocks are already uniform, and their $H$ blocks depend only on $G$ and fresh randomness. This is the reason for the reverse order. A polynomial number of applications of~\eqref{eq:decision} proves indistinguishability of the public keys. Challenge encryption is public, so the same holds for the IND-CPA experiments.

\paragraph{Hiding the bit.}
In the last experiment let $\Wcoins$ be the first $3Q$ columns of $W$ in $\Kenc$. Condition on all other public data $\Pi$, leaving $\Wcoins$ uniform. For fixed $G$, let $z(r)$ and $\sigma(r)$ be the correction and residual used by $\Apply_G$ on $(r,0)$, both zero on failure. The unshifted encryption state is
\[
         (\Wcoins r+g(r),\sigma(r)),\qquad g(r)=Hz(r).
\]
Here the functions $g$ and $\sigma$ are fixed given $\Pi$, since decomposition uses only $G$ and the padded coins. For any distinct $r,r'$, the two tags coincide with probability $2^{-Q}$ over $\Wcoins$. Indeed $\Wcoins(r+r')$ is uniform, regardless of $g(r)+g(r')$.

Fix a syndrome produced by exactly $a$ coin strings. Conditioned on this syndrome, $r$ is uniform over those strings. The collision probability of the tag, averaged over $\Wcoins$, is at most $2^{-Q}+1/a$, by separating identical from distinct coins. By Cauchy--Schwarz the distance of the joint distribution of $\Wcoins$ and the tag from that of $\Wcoins$ and an independent uniform tag is at most $\frac12\sqrt{2^Q/a}$. Average over syndromes, weighting each by its probability $a/2^{3Q}$, and apply Cauchy--Schwarz again. There are at most $2^Q$ possible syndromes, so for an independent uniform $U_Q\in\F^Q$,
\begin{equation}\label{eq:lhl}
 \TV\big((\Pi,\Wcoins,\sigma(r),\Wcoins r+g(r)),(\Pi,\Wcoins,\sigma(r),U_Q)\big)
 \le \tfrac12\sqrt{2^{2Q-3Q}}=\negl(n).
\end{equation}
The adversary chooses its messages before $r$ is sampled. Adding either message times $\one_Q$ to a uniform tag gives the same distribution. This proves security.

\paragraph{Compactness.}
The flag, tag and encoded syndrome occupy at most $2Q+1$ bits. After decoding the syndrome, decryption takes $O(Qk)$ bit operations. Neither bound depends on the circuit size or depth. All algorithms are polynomial time. This proves \cref{thm:generic}. \qed

\subsection{Why Keep a Residual?}\label{sec:residual}

One might try to eliminate the syndrome altogether by expressing $Ax$ exactly as a small sum of columns of $C$. Sparse decomposition and hiding together rule this out. In fact they give a direct construction of a collision-resistant hash function.

\begin{proposition}\label{prop:hash}
Under the hypotheses of \cref{thm:generic}, the map taking $r\in\F^{3Q}$ to the encoded residual on input $(r,0)$ (zero on failure) is a collision-resistant hash family with public key $G$ and output length at most $Q$.
\end{proposition}

\begin{proof}
Given $G$, suppose an efficient algorithm finds distinct padded inputs $x,x'$ with the same residual. Compute the corrections $z,z'$ and set $v=(x+x',z+z')$. For a good $G$, $Mv=0$ by cancellation of the equal residuals and the selected columns have total cost at most $2\varepsilon$. Test the parity of the corresponding labels in~\eqref{eq:decision}, returning a fixed answer if no collision is found. In the real experiment the parity is zero with probability at least $1-2\varepsilon$ given the collision and a good $G$, since the algorithm sees only $G$. In the uniform experiment the parity is fair since $x+x'\ne0$. A nonnegligible collision probability therefore contradicts~\eqref{eq:decision}.
\end{proof}

\section{Constructing the Gadget from Sparse LPN}\label{sec:maps}

A gadget at a large dimension can afford the cost of decomposing the monomial vector, but its residual may be too heavy for the next gate. We first show how to pass this residual to a gadget at a smaller dimension.

\subsection{Composing Two Gadgets}\label{sec:dimensions}

Let $G_H$ and $G_L$ be independent gadgets for a higher and a lower dimension. We specify them by the lower blocks of~\eqref{eq:gadget},
\[
  [\,A_H\mid C_H\mid P_H\,],\qquad [\,A_L^{\rm dir}\ A_L\mid C_L\mid P_L\,].
\]
Write the composite input as $x=(a,x_H)$, where $x_H$ is the input to $G_H$. The lower input has two parts. The columns of $A_L$ accept the residual $u$ of $G_H$. The optional block $A_L^{\rm dir}$ accepts a direct input $a$ of length $p_a$. We will use it only at the smallest dimension, for encryption coins. Let the decomposition bounds of the two gadgets be $(w_H,B_H,\varepsilon_H)$ and $(w_L,B_L,\varepsilon_L)$, respectively.

In terms of keys, the higher secret is $T_H=S_HP_H$, so the link columns are $\colvec{A_L}{P_H}$. For a target $F_a a+F x_H$, the composite key consists of a higher key with target $F$ and a lower key with target $[\,F_a\mid T_H\,]$, acting on $(a,u)$. The lower key incorporates the direct input and moves the term $T_Hu$ to the new secret.

\begin{theorem}[Composition]\label{thm:composition}
Suppose $A_L$ has as many columns as $P_H$ and $p_a+B_H\le w_L$. Form $G$ with the lower blocks below. The columns of $A,C,P$ correspond to $x=(a,x_H)$, $z=(u,z_L,z_H)$ and $\sigma$, respectively.
\begin{equation}\label{eq:compose}
 [\,A\mid C\mid P\,]=
 \left[\begin{array}{cc|ccc|c}
       A_L^{\rm dir} & 0   & A_L & C_L & 0   & P_L\\
       0   & A_H & P_H & 0   & C_H & 0
     \end{array}\right].
\end{equation}
The public description retains both layouts and their rates. We charge the link (the columns selected by $u$) at the rates of $A_L$. Then $G$ admits sparse decomposition with bounds
\[
             (w_H,B_L,\varepsilon_H+\varepsilon_L).
\]
If both component families satisfy hiding, so does the composite family. The reduction uses two applications of hiding for $G_L$ and one for $G_H$.
\end{theorem}

\begin{proof}
\emph{Decomposition.}
Fix a pair on which both decomposition guarantees hold, an event of overwhelming probability. For any $x=(a,x_H)$ of weight at most $w_H$, decompose $x_H$ with $G_H$ to obtain $z_H,u$. Since $\wt(u)\le B_H$, the pair $(a,u)$ has weight at most $w_L$. Decompose this pair with $G_L$ to obtain $z_L,\sigma$. The two identities are
\[
   A_H x_H+C_H z_H=P_Hu,\qquad
   A_L^{\rm dir}a+A_Lu+C_Lz_L=P_L\sigma.
\]
Reading the rows of~\eqref{eq:compose}, the vector $(a,x_H,u,z_L,z_H,\sigma)$ is a preimage of $(x,0)$ under $G$. Its residual is $\sigma$, and
\[
 \cost_G\big(x,(u,z_L,z_H)\big)
    =\cost_{G_H}(x_H,z_H)+\cost_{G_L}\big((a,u),z_L\big).
\]
The coefficients $u$ play two roles but are charged only once. The columns that cancel $P_Hu$ also supply $A_Lu$.

\emph{Hiding.}
Sample independent secret rows $s_L,s_H$. Write $b,d,h_L$ for the rows of noisy labels on $A_L^{\rm dir},A_L,C_L$, respectively, and $v,h_H$ for those on $A_H,C_H$. The public labels in the real experiment of~\eqref{eq:decision} are
\[
   \underbrace{[\,b\mid v\,]}_{\text{input labels}}
   \qquad\text{and}\qquad
   \underbrace{[\,d+s_HP_H\mid h_L\mid h_H\,]}_{\text{correction labels}}.
\]
The link includes the higher gadget's secret row $s_HP_H$. We have no guarantee of hiding if this row is exposed. We first hide it inside the link.
\begin{enumerate}[itemsep=3pt]
\item Apply hiding for $G_L$ to replace $(b,d)$ jointly by independent uniform rows. We can sample $s_H$ locally. Now $d+s_HP_H$ is uniform and independent of all the higher labels.
\item Apply hiding for $G_H$ to replace $v$ by a uniform row. We supply the uniform link without knowing $s_H$.
\item Reverse the first replacement on $d$ only. Given a lower challenge, ignore the labels on $A_L^{\rm dir}$, keep $b,v$ uniform, and sample $s_H$ to form the link and $h_H$.
\end{enumerate}
The last distribution has uniform input labels independent of the genuine correction labels given $G$, as required.
\end{proof}

We start with the largest dimension and adjoin one smaller gadget at a time. We use hiding once at the largest dimension and twice at each of the $J$ smaller dimensions, for at most $2J+1$ applications in all.

\subsection{A Gadget at One Dimension}\label{sec:scale}

Fix $N$ between $n$ and a polynomial in $n$. We give the construction for a local input width $p_i\le\lfloor N^{7/5}/4\rfloor$ at dimension $N=N_i$. The number of copies is $t=\lceil\log n\rceil\cdot\lceil(\log\log n)^{1/4}\rceil$. For each $\nu\in[t]$, sample an independent matrix $[A_i^{(\nu)}\mid C_i^{(\nu)}]$ consisting of $q_i=\lfloor q(N_i)/2\rfloor$ independent uniform triples in $[N_i]$. Its first $p_i$ columns form $A_i^{(\nu)}$. Set
\begin{equation}\label{eq:scale}
 A_i=\begin{pmatrix} A_i^{(1)}\\[-1pt]\vdots\\ A_i^{(t)}\end{pmatrix},\qquad
 C_i=\operatorname{diag}(C_i^{(1)},\ldots,C_i^{(t)}),\qquad
 M_i=[A_i\mid C_i].
\end{equation}
Define $G_i$ by~\eqref{eq:gadget} using $M_i$ and $P_i=I_{tN_i}$. Its residual occupies all $tN_i$ rows of $M_i$. Give each input column rate $\gamma_i$ and each correction column rate $\tau_{N_i}$, where
\[
              \gamma_i=\frac{1-(1-2\tau_{N_i})^t}{2}\le t\tau_{N_i}.
\]
Thus an input label has exactly the law of the sum of the corresponding $t$ noisy triple labels under the $t$ blocks of the secret. We keep every correction label separately. Two lemmas supply the properties in \cref{def:gadget}.

\begin{lemma}[Hiding at one dimension]\label{lem:local-decision}
Under \cref{ass:search}, the gadget $G_i$ built from~\eqref{eq:scale} satisfies~\eqref{eq:decision} for every sequence of dimensions $n\le N_i(n)\le\poly(n)$ and admissible widths $p_i(n)$.
\end{lemma}

We prove this lemma in \cref{sec:privacy}. The proof must show that an input label, the XOR of $t$ omitted bits, looks uniform even when every other triple label in each copy is given. The proof uses the other half of the sample budget only in the reduction to search.

The following lemma formalizes the routing problem from \cref{sec:overview-triples}.

\begin{lemma}[Routing]\label{lem:routing}
Let $C$ consist of $\lfloor N^{7/5}/4\rfloor$ independent uniform triples in $[N]$. Set $L_N=\lceil\Lambda N^{1/5}\rceil$ for a sufficiently large absolute constant $\Lambda$. There is a deterministic polynomial-time algorithm with the following property. With overwhelming probability over $C$, for every $y\in\F^N$ the algorithm on $(C,y)$ returns $z$ with
\begin{equation}\label{eq:routing}
 \wt(y+Cz)\le L_N,\qquad
 \wt(z)=O\big(\max\{\wt(y)-L_N,0\}\cdot\log N\big).
\end{equation}
\end{lemma}

We prove \cref{lem:routing} in \cref{sec:routing}. Its guarantee on $\wt(z)$ is within a logarithmic factor of the elementary lower bound $(\wt(y)-L_N)/3$, since a triple changes at most three positions.

\paragraph{Local decomposition.}
For a local input $x_i$ and each copy $\nu\in[t]$, apply \cref{lem:routing} to $y=A_i^{(\nu)} x_i$ using the first $\lfloor N_i^{7/5}/4\rfloor$ columns of $C_i^{(\nu)}$. There are enough columns by the bound on $p_i$. Pad the returned correction with zeros and concatenate across copies to form $z_i$. Return the residual $u_i=A_i x_i+C_i z_i$. In particular, on zero input return zero correction and zero residual. On the simultaneous routing event, each block of $u_i$ has weight at most $L_{N_i}$. Since $\wt(A_i^{(\nu)} x_i)\le 3\wt(x_i)$, we have
\begin{equation}\label{eq:localcost}
 \cost_{G_i}(x_i,z_i)=\gamma_i\wt(x_i)+\tau_{N_i}\wt(z_i)
             =O\big(t\log N_i\tau_{N_i}\wt(x_i)\big).
\end{equation}
Thus, for any chosen local input bound $w_i$, the gadget has residual bound $B_i=tL_{N_i}$ and cost bound $\varepsilon_i=O(t\log N_i\tau_{N_i}w_i)$.

\subsection{A Gadget for Quadratic Inputs}\label{sec:parameters}

\begin{theorem}[Binary gadgets from search sparse LPN]\label{thm:realization}
Under \cref{ass:search}, there is a binary gadget family satisfying \cref{def:gadget} with the parameters of~\eqref{eq:interface}, where $k=\Otilde(n)$ and $Q=\Otilde(n^{1/5})$. The public description and one set of at most $3Q$ rows of labels together take $\Otilde(n^3)$ bits.
\end{theorem}

\begin{proof}
Set the syndrome length, the number of predictions and the dimensions to be
\begin{equation}\label{eq:params}
  k=tn,\qquad Q=2tL_n\lceil\log(n+1)\rceil+1,\qquad N_i=2^in.
\end{equation}
Use the first $J$ such that $N_J\ge n^2(\log n)^{22}$. The exponent $22$ can be replaced by any fixed integer greater than $20$. We need $Q^2=o(N_J^{1/5})$, and $Q^2=O(n^{2/5}(\log n)^4(\log\log n)^{1/2})$. The parameters $p,B$ are as in~\eqref{eq:interface}.

\paragraph{Sampling $G$.}
Choose independent gadgets $G_i$ as in \cref{sec:scale}. We distinguish the width $p_i$ of a local input from its Hamming weight bound $w_i$.
\[
\begin{array}{c|c|c}
   \text{Dimension} & p_i & w_i \\ \hline
   N_J & p-3Q & 16Q^2\\
   N_i\ (0<i<J) & tN_{i+1} & tL_{N_{i+1}}\\
   N_0 & 3Q+tN_1 & 3Q+tL_{N_1}
\end{array}
\]
The widths fit the sample budgets for all large $n$. Below the largest dimension, $tN_{i+1}=2tN_i=o(N_i^{7/5})$ and $Q=o(n^{7/5})$. At the largest dimension $p=O((tn+Q)^2)=o(N_J^{7/5})$.

Starting with $G_J$, apply \cref{thm:composition} successively with $G_{J-1},\ldots,G_0$. The direct input block is empty except at $G_0$, where it consists of the first $3Q$ columns. At every step the composite gadget above dimension $N_i$ has residual length $tN_{i+1}$ and residual weight bound $tL_{N_{i+1}}$. Thus the displayed widths and weights meet both compatibility conditions of \cref{thm:composition}. The result is a gadget with $p$ input columns, the first $3Q$ at dimension $n$ and the remaining $p-3Q$ at dimension $N_J$.

\paragraph{Decomposing an input.}
As in \cref{fig:dimensions}, write $x=(a,x_J)$ with $a\in\F^{3Q}$. Start by decomposing $x_J$ with $G_J$. Having computed the local correction $z_i$ and residual $u_i$ at dimension $N_i$, use $x_{i-1}=u_i$ when $i>1$ and $x_0=(a,u_1)$ when $i=1$. The global correction contains all $J+1$ local corrections $z_i$ and the $J$ intermediate residuals $u_1,\ldots,u_J$, ordered as in~\eqref{eq:compose}. These residuals select the link columns. The algorithm uses only $G,x$ and reports failure if any local call fails.

\paragraph{Bounding the cost.}
With overwhelming probability all the local routing guarantees hold, by a union bound over $(J+1)t$ matrices. On this event the final residual $\sigma=u_0$ has weight at most $tL_n\le B$, since $\lceil\log(tn+1)\rceil\le 2\lceil\log(n+1)\rceil$ for large $n$. To bound the cost, use $w_J=o(N_J^{1/5})$ and $L_{N_{i+1}}=O(N_i^{1/5})$ at every smaller dimension. By \cref{thm:composition} and~\eqref{eq:localcost}, simultaneously for all $\wt(x)\le 16Q^2$,
\begin{align}
 \cost_G(x,z)
 &\le O\left(\sum_{i=0}^J t^2\log N_i\tau_{N_i}N_i^{1/5}
                +t\log n\,\tau_n Q\right) \notag\\
 &\le O\left(\frac{(J+1)t^2}{(\log n)^3\log\log n}
                +\frac{t^2}{(\log n)^2\log\log n}\right)
   = O\big((\log\log n)^{-1/2}\big)=o(1).
 \label{eq:rowerror}
\end{align}
Here $J=O(\log n)$ and $t=O\big(\log n\,(\log\log n)^{1/4}\big)$. This gives the required decomposition bound.

This calculation explains the four logarithmic factors in the noise rate. Routing costs one and summing over the dimensions costs another. The copies contribute twice, since we route in each copy and the incoming residual has $t$ blocks. The factor $\log\log n$ lets $t$ grow faster than $\log n$ while the cost still tends to zero.

\paragraph{Hiding and size.}
By \cref{lem:local-decision,thm:composition}, the full gadget satisfies~\eqref{eq:decision}. Indeed the number of replacements is polynomial, so any nonnegligible distinguishing advantage would yield an inverse-polynomial advantage for one sequence of local instances.

Each triple takes $O(\log N_i)$ bits to store, and the identity blocks are fixed. Each column of $M$ receives at most $3Q$ label bits. Since the dimensions grow geometrically, the total bit length is
\begin{equation}\label{eq:size}
 O\left(\sum_{i=0}^J t q_i(\log N_i+Q)\right)
       =\Otilde\left(N_J^{7/5}n^{1/5}\right)=\Otilde(n^3).
\end{equation}
\end{proof}

\subsection{Leveled FHE from Sparse LPN}\label{sec:size}

\begin{corollary}\label{thm:main}
Under \cref{ass:search}, there is a compact, IND-CPA secure public-key leveled FHE scheme for Boolean circuits. For security parameter $n$ and polynomial depth bound $D$, the bit lengths satisfy
\[
  |\mathrm{ct}|=\Otilde(n^{1/5}),\quad
  |\sk|=\Otilde(n^{6/5}),\quad
  |\pk|=\Otilde(n^{8/5}),\quad
  |\ek|=\Otilde(Dn^3).
\]
\end{corollary}

\begin{proof}
Apply \cref{thm:generic} to the gadget of \cref{thm:realization}. One public gadget and three keys per level give the evaluation key bound. We can shorten the encryption key because its inputs have a special form.

For the encryption input $(r,0)$ all local inputs, corrections and residuals above dimension $n$ vanish. The link coefficients vanish too. The public encryption key therefore needs only the bottom direct input columns, the bottom local correction columns and their labels from $\Kenc$. To encrypt, run the bottom decomposition on $(r,0)$ and use just these columns in~\eqref{eq:apply}. This produces the same ciphertext as the full algorithm even when a bottom call reports failure. The shorter key is public postprocessing of the full key, so the security proof is unchanged. Its length is $O(t q_0(\log n+Q))=\Otilde(n^{8/5})$.

The two secret matrices take $2Qk=\Otilde(n^{6/5})$ bits. The ciphertext length is at most $2Q+1=\Otilde(n^{1/5})$. The number of dimensions, the matrices, and the monomial vectors all have polynomial size. The routing algorithm runs in polynomial time even on failure. Uniform sampling from a finite range can be implemented by rejection from the next power of two, with a fixed fallback after $n$ trials. This changes the experiment by negligible statistical distance. The noise rates are sampled exactly by using individual errors or their XORs. \end{proof}

Appendix~\ref{app:noise} gives the tradeoff between noise rate and evaluation key size. Appendix~\ref{app:common} shows that we can also use a common error rate and exactly three ones per column of $M$. Appendix~\ref{app:fixed-sparsity} extends the construction to every fixed sparsity $d\ge 3$ under the corresponding search assumption, with recovery up to global complement for even $d$.

\section{A Combinatorial Lemma for Random Triples}\label{sec:routing}

In this section we prove \cref{lem:routing}. We are given a matrix $C$ of $\lfloor N^{7/5}/4\rfloor$ random triples and a syndrome $y\in\F^N$. We must reduce the weight of $y$ to at most $L_N=\lceil\Lambda N^{1/5}\rceil$. We will reduce the weight by at least one at a time, using $O(\log N)$ columns of $C$ in each step. A single matrix $C$ must work for every $y$, including syndromes chosen after seeing $C$.

\subsection{A Step that Saves One Position}\label{sec:step}

We call the nonzero coordinates of the current syndrome \emph{active}. If there are more than $L_N$ active coordinates, let $\mathcal{T}$ be the set of the first $L_N+1$ of them, and let $\theta=|\mathcal{T}|$. In each step, we toggle more coordinates inside $\mathcal{T}$ than outside it. This guarantees progress without knowing anything about the active coordinates outside $\mathcal{T}$.

A single column that meets $\mathcal{T}$ twice would suffice. But for a fixed $\mathcal{T}$, the expected number of such columns is only $O(N^{7/5}(\theta/N)^2)=O(N^{-1/5})$. We therefore combine several columns.

When adding triples, we write $(i_1,\ldots,i_r)=e_{i_1}+\cdots+e_{i_r}$, where $e_i$ is the $i$-th unit vector over $\F$. Repeated indices cancel in pairs.

Consider triples of the form $(a_i,b_i,\alpha_i)$ with $\alpha_i\in\mathcal{T}$ and $a_i,b_i\notin\mathcal{T}$. We view each such triple as a \emph{vertex} $i$ of a directed graph. Its \emph{ports} are $a_i,b_i$. We call $\alpha_i$, the unique coordinate of the triple in $\mathcal{T}$, the \emph{active coordinate} of vertex $i$. A triple $(b_i,a_j,w)$ with a \emph{helper} $w\notin\mathcal{T}$ serves as an \emph{arc} from $i$ to $j$. Along a path, the internal ports cancel. For example,
\[
  (a_1,b_1,\alpha_1)+(b_1,a_2,w)+(a_2,b_2,\alpha_2)=(a_1,b_2,\alpha_1,\alpha_2,w).
\]
In general, a path with $v$ vertices contributes $v$ occurrences of coordinates in $\mathcal{T}$, $v-1$ helpers, and two exposed ports. Compared to the $v$ positions it cancels, the path adds only $v-1$ new positions, apart from its ports. But closing the ports with one more triple would add one more position, which offsets the saving.

Now take two paths, with exposed ports $a,b$ and $a',b'$. The three additional columns in \cref{fig:paths} close both paths according to the identity
\[
  \underbrace{(a,a',g)}_{\text{left}}+\underbrace{(b,b',g')}_{\text{right}}+\underbrace{(g,g',w)}_{\text{bridge}}=(a,a',b,b',w).
\]
Each path saves one position, and the bridge costs one. If the paths have $v_1$ and $v_2$ vertices, and their $v_1+v_2$ coordinates in $\mathcal{T}$ are all distinct, then the weight of the syndrome changes by at most
\[
  \underbrace{-(v_1+v_2)}_{\text{active coordinates}}+\underbrace{(v_1-1)+(v_2-1)}_{\text{path helpers}}+\underbrace{1}_{\text{bridge}}=-1.
\]
Repeated helpers, or helpers that are already active, can only improve this bound. This explains an asymmetry in the search below. We must check that the active coordinates of the vertices are distinct, but we may ignore the identities of the helpers.

\subsection{Building the Graphs for a Fixed Set}\label{sec:supply}

Fix a set $\mathcal{T}$ of size $\theta=L_N+1$. Choose a sufficiently large integer $c_0$, independent of $\Lambda$, and let $P=\lfloor\sqrt{N\theta}\rfloor$. Split $[N]\setminus\mathcal{T}$ into seven disjoint pools of nearly equal size,
\[
  \mathcal{A}_1,\ \mathcal{B}_1,\ \mathcal{A}_2,\ \mathcal{B}_2,\ \mathcal{G},\ \mathcal{G}',\ \mathcal{W}.
\]
Also split the columns of $C$ into seven blocks of nearly equal size: two for vertices, two for arcs, two for side triples, and one for bridges. Each role below uses its own block. We use fixed partitions, scan columns in order, and break ties deterministically. We report failure if a scan ends before it fills its quota.

Throughout, we distinguish the information that the algorithm uses from coordinates that appear in a triple but do not yet affect any choice.
\begin{enumerate}
\item In each graph $\mu\in\{1,2\}$, greedily select $P$ vertex triples $(a_i^{(\mu)},b_i^{(\mu)},\alpha_i^{(\mu)})$ with $a_i^{(\mu)}\in\mathcal{A}_\mu$, $b_i^{(\mu)}\in\mathcal{B}_\mu$ and $\alpha_i^{(\mu)}\in\mathcal{T}$, using each port at most once. Test only whether $\alpha_i^{(\mu)}$ belongs to $\mathcal{T}$, without using its precise value. Then keep the first $c_0P$ arcs $(b_i^{(\mu)},a_j^{(\mu)},w)$ with $w\in\mathcal{W}$.
\item Keep $P$ left triples $(a_i^{(1)},a_{i'}^{(2)},g)$ with distinct $g\in\mathcal{G}$, and $P$ right triples $(b_j^{(1)},b_{j'}^{(2)},g')$ with distinct $g'\in\mathcal{G}'$. At this point, test only that the ports belong to the selected sets, without using their indices.
\item Greedily match $\lfloor P/2\rfloor$ left-right pairs using bridge triples $(g,g',w)$ with $w\in\mathcal{W}$, using each kept $g$ and $g'$ at most once. This step looks only at the coordinates in $\mathcal{G}$, $\mathcal{G}'$ and $\mathcal{W}$.
\end{enumerate}

\paragraph{Supply of triples.} Each block contains $\Theta(N^{7/5})$ independent columns. During the vertex search, only a vanishing fraction of each port pool is used, even at the last step. So each fresh column qualifies with probability $\Omega(\theta/N)$. For an arc, we need a port in each of two sets of size $P$ and a helper in a set of size $\Theta(N)$, which happens with probability $\Omega((P/N)^2)$. The same estimate applies to side triples. In the bridge search, at least half of the selected coordinates on each side remain available at every step, so it also meets this bound.

The choice $P=\lfloor\sqrt{N\theta}\rfloor$ balances these probabilities. For every role, multiplying the block size by the lower bound on the qualification probability gives, up to absolute constants,
\[
  N^{7/5}\cdot\frac{\theta}{N}=N^{2/5}\theta\asymp\sqrt{\Lambda}\cdot P.
\]
This also explains the threshold $N^{1/5}$. Balancing $N^{7/5}\cdot\theta/N$ against $\sqrt{N\theta}$ gives $\theta$ of order $N^{1/5}$.

Formally, until a quota is reached, the number of qualifying columns dominates a binomial process with success probability $c\theta/N$, for an absolute constant $c>0$. We choose $\Lambda$ large enough in terms of $c_0$ that the mean of this binomial process, run over the entire block, is at least twice every quota. By a binomial tail bound, each block fails with probability $\exp(-\Omega(P))$.

\subsection{One Matrix for All Syndromes}\label{sec:coverage}

We first record the distribution of the information that the algorithm has not used. Condition on the complete record of the successful scans, excluding the active coordinates of selected vertices, the arc endpoints, and the graph indices of selected side triples. The scans never inspect these fields beyond the specified membership tests. Then the arcs in each graph are independent uniform ordered pairs from $[P]^2$. The vertices' active coordinates are independent and uniform in $\mathcal{T}$. For the side triples, conditioned on their coordinates in $\mathcal{G}$ and $\mathcal{G}'$ and on the membership tests, the graph indices are independent and uniform in their graphs. These statements follow from symmetry within each pool and independence between columns. In particular, filling a quota never looks at the values that we have deferred.

\paragraph{Many short paths after deletions.} Fix a small absolute constant $\gamma$, say $\gamma<1/10$, and let $\Delta=\lceil\gamma P\rceil$. We say that a graph has the \emph{cut property} if for every two disjoint sets $X,X'$ of $\Delta$ vertices, there is an arc from $X$ to $X'$. For either graph, the probability that the cut property fails is at most
\[
  3^P\cdot\big(1-\Delta^2/P^2\big)^{c_0P}\le\exp\big((\ln3-c_0\gamma^2)P\big).
\]
Choosing $c_0$ large enough in terms of $\gamma$ makes this exponentially small in $P$.

Fix a graph with the cut property, and delete any set of at most $\Delta$ vertices. In the remaining graph, repeatedly prune any nonempty set $U$ of at most $\Delta$ vertices that has fewer than $|U|$ out-neighbors outside $U$ among the remaining vertices. We claim that this pruning removes fewer than $\Delta$ additional vertices in total. Otherwise, consider the first time the number of pruned vertices reaches $\Delta$. At that time they form a set of size at most $2\Delta$ with fewer than $2\Delta$ remaining out-neighbors. Since $\gamma<1/10$, at least $\Delta$ vertices are neither deleted nor pruned nor out-neighbors of the pruned set. There is no arc from the pruned set to them, contradicting the cut property.

So at least $P-2\Delta$ vertices survive. Starting from any survivor, the set of vertices reachable within $r$ steps at least doubles with $r$ until it has size at least $\Delta$. Hence, after any deletion of at most $\Delta$ vertices, a fresh uniform ordered pair of vertices is joined by a path with at most $\lceil\log N\rceil$ arcs with probability at least $(P-2\Delta)\Delta/P^2$. The pruning procedure is only used in the analysis.

During a step of the algorithm, we \emph{retire} a vertex as soon as we reveal its active coordinate. Retired vertices are unavailable to subsequent trials in the same step. For a matched pair the algorithm searches in each graph from the vertex indexed by the left triple to the one indexed by the right triple. It uses breadth-first search on the nonretired vertices and breaks ties by vertex index independently of the active coordinates. A retired endpoint makes the trial fail. Otherwise the search finds a shortest path if one exists. The probability bound above requires a uniform pair of endpoints. It would not suffice if testing a bridge had already biased their choice. This is why the side triples are chosen before their graph indices are revealed.

\paragraph{Trials.} Process $\lfloor\Delta/(2(\lceil\log N\rceil+1))\rfloor$ matched pairs in order. For each pair, reveal its four graph indices. In each graph, search for a simple path with at most $\lceil\log N\rceil$ arcs between the corresponding endpoints, allowing a path with a single vertex. If either path does not exist, continue to the next pair. Otherwise, reveal the active coordinates of the vertices on both paths and retire all these vertices for later trials, even if two have the same active coordinate. If the coordinates revealed in this trial are all distinct, output the correction.

At most $\Delta$ vertices per graph are retired over all trials. Conditioned on the past, the endpoints of the next pair are still uniform and independent. So each trial finds both paths with probability at least $\big((P-2\Delta)\Delta/P^2\big)^2$, which is bounded below by an absolute constant. Given the paths, the probability that two of the newly revealed active coordinates coincide is $O((\log N)^2/\theta)=o(1)$. So every trial succeeds with probability bounded below by an absolute constant, conditioned on the past. The probability that $q$ consecutive trials fail is therefore at most $\exp(-\Omega(q))$, even though the trials are dependent.

\paragraph{Completing the proof.} Fix a set $\mathcal{T}$. Since there are $\Theta(P/\log N)$ trials, the steps above fail with probability $\exp(-\Omega(P/\log N))$. Since $\binom{N}{\theta}\le\exp(O(\theta\log N))$ and $P=\Theta(N^{3/5})$, a union bound shows that with overwhelming probability over $C$, the steps succeed for every set $\mathcal{T}$ of size $L_N+1$ simultaneously.

The algorithm proceeds as follows. While the syndrome has more than $L_N$ active coordinates, it lets $\mathcal{T}$ be the first $L_N+1$ of them and runs the steps above, starting with no retired vertices. The two paths and the three closing triples use $O(\log N)$ columns, and reduce the weight by at least one. It then recomputes the syndrome and repeats. Columns may be used again in later steps, since the good event covers every set $\mathcal{T}$. The output $z$ is the sum of the indicator vectors of all selected columns, so reused columns may cancel. The algorithm reports failure if a quota is missed or no trial succeeds. On the good event, it never fails, and it satisfies~\eqref{eq:routing}. \qed

\section{From Search to Hiding at One Dimension}\label{sec:privacy}

We prove \cref{lem:local-decision}. At a fixed dimension, an input label is the XOR of $t$ noisy parities, one from each copy. A correction label is a single noisy parity. Our goal is to replace the input labels by independent uniform bits while leaving the correction labels intact.

Fix one input position. We can reveal every individual label at the other positions, even those published only through their XOR. Is the XOR at the chosen position still unpredictable? We first show that, in a single copy, every efficient predictor has at least a constant probability of error on the missing label. This step adapts the search-to-prediction argument of Applebaum, Barak, and Wigderson~\cite[Theorems 6.2 and 6.5]{ABW10}. We then amplify across copies.

\subsection{Predicting an Omitted Label}\label{sec:omitted}

Sample $\lfloor q(N)/2\rfloor$ random triples and their noisy labels under one uniform secret $s\in\F^N$. Omit the label at a fixed position, retaining the triple itself. Write $X$ for the resulting view and $b^\ast$ for the omitted noisy label. By symmetry we may take the omitted position to be the last one.

\begin{lemma}\label{lem:omitted}
Under \cref{ass:search}, there is a constant $\delta>0$ such that for every polynomial-size predictor and all sufficiently large $N$, the probability of predicting $b^\ast$ from $X$ is at most $1-\delta$.
\end{lemma}

\begin{proof}
Fix a sufficiently small constant $\delta>0$. Suppose a predictor succeeds with probability greater than $1-\delta$ for infinitely many $N$. On these dimensions its success probability for the noiseless parity is at least as large. Indeed, the omitted noise bit is independent of the view and flips the parity with probability below $1/2$.

Each triple lets us check one coordinate using estimates of the other two. Complementing both estimates leaves their sum unchanged, so it suffices to estimate the secret up to global complement.

Use the first $\lfloor q(N)/2\rfloor-1$ samples as the labeled part of every view. Reserve $\lceil c_1N\log N\rceil$ fresh samples for the checks, where $c_1$ is a sufficiently large constant. These fit since $q(N)=\lceil N^{7/5}\rceil$.

\paragraph{Relative estimates.}
Choose $j_0$ uniformly in $[N]$, independently of the samples and secret. We first estimate $r_j=s_j+s_{j_0}$ for every $j$. Set $\widehat r_{j_0}=0$. For each $j\ne j_0$, draw a fresh uniform pair $\{a,b\}$ from $[N]\setminus\{j,j_0\}$. Run the predictor separately with $\{j,a,b\}$ and $\{j_0,a,b\}$ as the unlabeled triple. Take the sum of its two answers as $\widehat r_j$, since the two noiseless parities sum to $r_j$.

Averaging over $j_0$ and a uniform $j\ne j_0$, each triple is uniform by symmetry and independent of the secret and labeled samples. Thus each call has the required marginal distribution. A union bound gives $\mathbb E[\wt(\widehat r+r)/N]\le 2\delta$ without any independence between predictions. Put $\eta=\sqrt{2\delta}$. By Markov's inequality, $\wt(\widehat r+r)\le\eta N$ with probability at least $1-\eta$.

\paragraph{Correcting the estimates.}
Fix $s,j_0,\widehat r$ satisfying this bound. In the fresh block, each triple $\{j,a,b\}$ with label $y$ casts the vote $y+\widehat r_a+\widehat r_b$ for $s_j$. Indeed, the reference bit cancels in
\[
   (s_j+s_a+s_b)+r_a+r_b=s_j.
\]
This holds also for $j=j_0$. A vote has error probability at most $\tau_N+2\eta N/(N-1)$, which is below $1/4$ for sufficiently small $\delta$ and large $N$.

For each fixed $j$, every fresh sample contains $j$ with probability $3/N$. Conditional on which samples contain $j$, their remaining pairs and noise bits are independent across samples. For sufficiently large $c_1$, binomial tail bounds give probability $o(1/N)$ of fewer than $c_1\log N$ votes and, given at least that many votes, probability $o(1/N)$ that at least half are wrong. By a union bound over $j$, all majorities are correct with probability $1-o(1)$. Thus we recover $s$ with probability at least $1-\eta-o(1)>2/3$ for infinitely many $N$, contradicting \cref{ass:search}.
\end{proof}

\subsection{Amplification by XOR}\label{sec:xor}

We use signs $\chi=(-1)^{b^\ast}$, so XOR becomes multiplication. The correlation of two signs $U,V$ is $\mathbb{E}[UV]$. Orienting a predictor means choosing whether to negate its output. We give the amplification argument for any efficiently samplable pair consisting of a view and a hidden sign. For background on XOR lemmas, see~\cite{GNW95}.

\begin{lemma}\label{lem:xor}
Let $(X,\chi)$ be an efficiently samplable distribution ensemble indexed by $N$, with $\chi\in\{-1,1\}$. Suppose there is a constant $\delta>0$ such that every polynomial-size predictor of $\chi$ from $X$ succeeds with probability at most $1-\delta$ for all sufficiently large $N$. For any polynomially bounded $t=\omega(\log N)$ and independent copies $(X_a,\chi_a)$,
\[
  \Big(X_1,\ldots,X_t,\ \prod_{a=1}^t\chi_a\Big)\capprox\big(X_1,\ldots,X_t,\ U_\pm\big),
\]
where $U_\pm$ is an independent uniform sign.
\end{lemma}

\begin{proof}
Given the views, test a uniform candidate sign with a distinguisher $\mathcal D$. Keep the sign if $\mathcal D$ accepts and flip it otherwise. The correlation of this prediction with the product equals twice the difference between the acceptance probabilities in the two experiments. Let $f$ be the expected output sign of this predictor given the views, so $|f|\le1$. If the distinguishing advantage is nonnegligible, the absolute correlation is at least $\alpha=N^{-c}$ for some fixed positive integer $c$ and infinitely many $N$.

For $0\le j\le t$, let
\[
  c_j=\max_{\pi}\Big|\mathbb{E}\Big[f(\pi,X_1,\ldots,X_j)\cdot\prod_{a=1}^j\chi_a\Big]\Big|,
\]
where $\pi$ ranges over fixed prefixes of $t-j$ views. Conditioning on the first remaining pair and using the triangle inequality gives
\[
  1\ge c_0\ge c_1\ge\cdots\ge c_t\ge\alpha.
\]
Since $c_t/c_0\ge\alpha$, some ratio $c_j/c_{j-1}$ is at least $\alpha^{1/t}=1-o(1)$. Fix such a $j$ and a maximizing prefix $\pi$, and orient $f$ so that this correlation is positive. These choices take polynomially many bits of advice. For a view $X$, put
\[
  v(X)=\mathbb{E}\Big[f(\pi,X,X_2,\ldots,X_j)\cdot\prod_{a=2}^j\chi_a\Big].
\]
The bound $|v(X)|\le c_{j-1}$ holds for every $X$, while $\mathbb{E}[\chi v(X)]=c_j$. Thus the correlation nearly attains the pointwise upper bound.

To estimate $v(X)$, draw the remaining pairs, run the predictor afresh on the completed list of views, and multiply its output sign by $\prod_{a=2}^j\chi_a$. This gives a sign with mean $v(X)$. Average $\lceil N^{2c+2}\rceil$ independent such signs to obtain $\widehat v(X)$. By a variance bound the expected absolute error is $o(\alpha)$. Let $\widehat\chi$ be the sign of the estimate, breaking ties arbitrarily. Then
\[
  \chi v(X)\le c_{j-1}\cdot\mathbf{1}\{\widehat\chi=\chi\}+|v(X)-\widehat v(X)|.
\]
Taking expectations, the predictor succeeds with probability at least $(c_j-o(\alpha))/c_{j-1}=1-o(1)$ for infinitely many $N$. This contradicts the hypothesis.
\end{proof}

\subsection{Replacing the Input Labels}\label{sec:local-hybrid}

\begin{proof}[Proof of \cref{lem:local-decision}]
Fix $i$ and write $N=N_i$. Split the uniform secret row into $t$ blocks of length $N$. The stacked input matrix sums the parities from the different blocks, whereas the block diagonal correction matrix keeps them separate. To generate the noise, give each triple in each copy a fresh error of rate $\tau_N$ and sum the $t$ noisy labels at each input position. This realizes the prescribed input error rate
\[
  \frac{1-(1-2\tau_N)^t}{2}.
\]
Different positions use disjoint sets of errors. Thus the resulting noise bits are independent of one another and of the correction errors.

Replace the $p_i$ input labels by independent uniform bits from left to right. At position $j$, take $t$ independent views from \cref{lem:omitted}, together with a candidate bit for the XOR of their omitted labels. In each copy permute the triples and their labels to move the omission to position $j$. Use the triples to build $G_i$, appending the prescribed identity blocks. All correction labels are visible in the views. Fill the input positions before $j$ with independent uniform bits, insert the candidate at $j$, and compute each subsequent label by summing its visible labels across copies. The real XOR and a uniform candidate give exactly the two adjacent experiments.

By \cref{sec:scale}, $t=\omega(\log N)$ since $n\le N\le\poly(n)$. To make the change of security parameter explicit, suppose the two endpoints were distinguishable with nonnegligible advantage. For infinitely many $n$, one of the $p_i$ steps would have inverse-polynomial advantage. Pass to a subsequence of distinct $N$ and hardwire the corresponding $n$, parameters and position $j$ at each such $N$. The resulting circuits have polynomial size and inverse-polynomial advantage in $N$ on this subsequence. Use $t=t(n)$ there and $t=\lceil\log^2 N\rceil$ elsewhere. This is a polynomially bounded sequence with $t=\omega(\log N)$, contradicting \cref{lem:omitted,lem:xor}.
\end{proof}

The proof treats every input column of $G_i$ in the same way. In particular, at the smallest dimension it covers the direct input and the columns used to pass the next residual. \Cref{thm:composition} now gives~\eqref{eq:decision} for the full gadget.

\bibliographystyle{alpha}
\clearpage
\phantomsection\addcontentsline{toc}{section}{References}
\bibliography{refs}

\clearpage
\appendix
\section{Security against Uniform Adversaries}\label{app:uniform}

Suppose \cref{ass:search} holds against uniform probabilistic polynomial-time algorithms, with success averaged over the instance and the algorithm's coins. Fix an efficiently computable polynomial depth bound $D(n)$. We show how to choose the hybrid step and the prefix of \cref{lem:xor} uniformly. The scheme is unchanged.

\paragraph{Listing the predictors.}
Suppose a uniform adversary has nonnegligible advantage. In the last experiment of \cref{sec:security}, the encryption key's uniform input labels hide the challenge bit by~\eqref{eq:lhl}. The adversary's success probabilities in the original and final experiments therefore differ by an inverse polynomial for infinitely many $n$.

The proof of \cref{sec:security} replaces the rows of $W$ in reverse order of key generation, ending with the encryption key. For a chosen row the reduction uses the challenge gadget $G$ for every key. It generates earlier keys honestly, computes the current target from the earlier secrets, and samples the correction labels of later keys with fresh coins while keeping their input blocks $W$ uniform. It can run both stages of the adversary and test whether the adversary guessed the challenge bit. If the encryption key is shortened, it simply gives the adversary the prescribed bottom columns and labels.

For each row, expanding \cref{thm:composition} gives at most $2J+1$ applications of hiding across all dimensions. Each lower-dimensional gadget occurs twice, once to randomize its input labels and once to restore the labels on the columns carrying the upper residual. The top gadget occurs once. At the bottom the first replacement includes both the $3Q$ direct columns and the columns for the link. The reverse replacement keeps the direct labels uniform. Each occurrence in turn gives a hybrid over the input positions of that gadget, as in \cref{lem:local-decision}.

Fix an integer $K$ such that for all sufficiently large $n$, every dimension $N_i$ satisfies $N_i\le n^K$. Given a challenge dimension $N$, list all $n$ satisfying $n\le N\le n^K$ for which $N_i=N$ for some $i$. For each such $n$, enumerate every key and row, occurrence of this dimension in the reduction, input position and orientation. Apply the conversion in \cref{lem:xor} to each test to obtain a list of sign predictors. The list has polynomial length in $N$, and $t(n)=\omega(\log N)$ uniformly over this list. Since the total hybrid loss is polynomial, for infinitely many $N$ at least one predictor has correlation at least $2L$, where $L=N^{-c}$ for a sufficiently large fixed integer $c$.

We can generate the views, hidden signs and all simulation coins ourselves. Estimate each correlation to within $L/4$ using independent samples and select the predictor with the largest estimate. Except with negligible probability, the chosen predictor has correlation $a\ge L$ on this subsequence. We have yet to use the real view.

\paragraph{Choosing the prefix.}
Let $\delta_0$ be the constant in the uniform version of \cref{lem:omitted}, whose proof is uniform. Choose $0<\delta<1/8$ sufficiently small in terms of $\delta_0$. Start with the empty prefix and maintain an oriented predictor of correlation $a\ge L$ with the product of the remaining signs. Define $v(X)$ as in \cref{lem:xor} by averaging over the other remaining pairs and the predictor's coins. Thus $\mathbb E[\chi v(X)]=a$.

Estimate $a$ and estimate $v(X)$ on $\lceil N/(\delta L)\rceil$ fresh probe views, all to within $\delta L/4$. If some probe satisfies
\[
  |\widehat v(X)|>(1+2\delta)\widehat a,
\]
append that view to the prefix and orient the predictor by the sign of the estimate. With accurate estimates the new correlation is $|v(X)|>(1+\delta)a$. Since $a\le1$, we can extend the prefix only $O(\log N)$ times, fewer than $t$ for large $N$.

If no probe qualifies, except with negligible probability the current predictor satisfies
\[
  \Pr_X\big[|v(X)|>(1+3\delta)a\big]\le\delta L.
\]
Indeed, every probe in this event qualifies when the estimates are accurate. If the event has probability greater than $\delta L$, the chance of missing it is at most $\exp(-N)$. These bounds apply conditionally at every step. By Hoeffding's inequality, $O(N/(\delta L)^2)$ fresh samples per estimate suffice for all estimates to be accurate except with negligible probability.

\paragraph{Using the challenge.}
Given the real view, estimate $v$ with expected absolute error at most $\delta L/4$ and output its sign. The exceptional set above contributes at most $\delta L$ to the correlation. Elsewhere use $(1+3\delta)a$ in place of $c_{j-1}$ in \cref{lem:xor}. Conditional on successful preprocessing, our success probability is at least
\[
  \frac{a-\delta L-\delta L/4}{(1+3\delta)a}
  \ge \frac{1-5\delta/4}{1+3\delta}>1-\delta_0/2.
\]
Even after accounting for preprocessing failures, this contradicts the uniform version of \cref{lem:omitted}. The algorithm caps all loops at the stated polynomial bounds and outputs an arbitrary bit if the list is empty or a bound is exceeded.

\section{Shorter Evaluation Keys at Lower Noise Rates}\label{app:noise}

The largest LPN dimension determines the length of the evaluation key. If sparse LPN is hard at a polynomially lower noise rate, we can reduce the largest dimension $N_J$.

\begin{corollary}\label{cor:noise}
Fix a rational $\beta>1/5$, and suppose \cref{ass:search} holds with noise rate $2^{-\lceil\beta\log N\rceil}$ in place of $\tau_N$. Let
\[
  c^\ast=\max\{10/7,\ 2/(5\beta)\}.
\]
Then we obtain the same ciphertext, secret-key and encryption-key lengths as in \cref{thm:main}, with an evaluation key of $\Otilde(D\cdot n^{1/5+7c^\ast/5})$ bits.
\end{corollary}

\begin{proof}
Choose a constant number of rational exponents
\[
  1=c_0<c_1<\cdots<c_J=c^\ast\qquad\text{with}\qquad c_{i+1}/c_i<\min\{7/5,\ 5\beta\}.
\]
This is possible since the minimum exceeds one. Let $N_i=\lceil n^{c_i}\rceil$ for $i<J$, and $N_J=\lceil n^{c^\ast}(\log n)^\kappa\rceil$ for a fixed integer $\kappa>30$. We keep $k,t,Q$ as in \cref{sec:parameters}, retain the $3Q$ direct inputs at dimension $n$, and use the new noise rate throughout.

The bound $c_{i+1}/c_i<7/5$ ensures that $tN_{i+1}=o(N_i^{7/5})$, so the input of each dimension fits. The input of the largest dimension has length $O((tn+Q)^2)$, which fits since $7c^\ast/5\ge2$, with the logarithmic factor in $N_J$ covering the case of equality. At a dimension below the largest, the cost from the incoming link and its local corrections is
\[
  O\big(t^2\log N_iL_{N_{i+1}}N_i^{-\beta}\big)=\Otilde\big(n^{c_{i+1}/5-\beta c_i}\big)=o(1),
\]
where the exponent is negative by the bound $c_{i+1}/c_i<5\beta$. The largest dimension contributes
\[
  O\big(t\log N_JQ^2N_J^{-\beta}\big)=O\big(n^{2/5-c^\ast\beta}(\log n)^{6-\kappa\beta}(\log\log n)^{3/4}\big)=o(1),
\]
even when $c^\ast\beta=2/5$. The direct input at the bottom and its corrections cost $\Otilde(n^{1/5-\beta})=o(1)$. Hence~\eqref{eq:decomposition} still holds. The security proof only needs that the noise rate tends to zero, that the assumed search problem is hard, and that $t=\omega(\log N_J)$. Finally, substituting $N_J$ into~\eqref{eq:size} gives the stated key length. The input block $W$ has $\Otilde(n^{11/5})$ bits, and $11/5\le1/5+7c^\ast/5$.
\end{proof}

The point at which the exponent stops improving has a simple explanation. At first, the largest dimension is determined by the number of noisy labels selected by the monomial vector. Eventually, it is determined by the full length of this vector, even though most of its entries are zero.

\begin{center}
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Noise exponent $\beta$ & Largest dimension exponent $c^\ast$ & Key length exponent per level\\
\midrule
$0.21$ & $40/21$ & $43/15$\\
$0.25$ & $8/5$ & $61/25$\\
$\beta\ge 7/25$ & $10/7$ & $11/5$\\
\bottomrule
\end{tabular}
\end{center}

The range of interest is therefore $1/5<\beta\le7/25$. Beyond it, the bound on the key length no longer improves. Each choice of $\beta$ uses its own assumption. Since the number of dimensions depends on the gap $\beta-1/5$, the proof does not directly extend to a gap that tends to zero.

\section{The Degree of a Voting Rule}\label{app:voting}

G\'acs~\cite[Section~6, Problem~4]{Gacs} proposes using two successive layers of ternary majority for reliable computation. Together, the two layers define a \emph{voting rule} on nine input bits. How does this rule compare with other Boolean functions of the same degree? We show that for sufficiently small error rates, among all voting rules of degree at most four on independent samples, this rule minimizes the larger of the two error probabilities, one for each underlying bit $b$. We then ask what degree is necessary for one wiring to correct all admissible error patterns, as required in \cref{prop:gate}.

\paragraph{How many errors can a voting rule tolerate?}
Let $f:\F^k\to\F$ satisfy $f(b\one_k)=b$ for both bits $b$. Write
\[
  d(f)=\min\{\wt(x): b\in\F,\ x\in\F^k,\ f(b\one_k+x)\ne b\}.
\]
Thus $f$ tolerates $d(f)-1$ arbitrary errors at either constant word. Equivalently, $f$ is a $(d(f)-1,k-d(f)+1)$ approximate majority in the terminology of Kopparty and Srinivasan~\cite[Definition~2]{KS}. Throughout this appendix, degree refers to the unique multilinear polynomial over $\F$.

\begin{lemma}\label{lem:vote-degree}
If $d(f)=d$ and $q$ is the least power of two at least $d$, then $\deg f\ge q$. Majority on $2d-1$ bits attains equality.
\end{lemma}

\begin{proof}
Both $f(x)$ and $1+f(\one_k+x)$ vanish on inputs of weight less than $d$. Hence neither polynomial has a term of degree less than $d$, as is seen by evaluating on subsets in increasing order of size. Substitute the same formal variable $T$ for every input of $f$, obtaining $P(T)\in\F[T]$ without reducing powers of $T$. Then
\[
  T^d\mid P(T),\qquad (1+T)^d\mid 1+P(T).
\]
Since $(1+T)^q=1+T^q$, the product $T^d(1+T)^d$ divides $P(T)+T^q$. If $\deg f<q$, the latter polynomial has degree exactly $q<2d$, a contradiction.

For majority on $2d-1$ bits, the coefficient of a monomial of degree $j\ge d$ is the sum of the values on all subsets of its support, namely $\sum_{i=d}^j\binom ji=\binom{j-1}{d-1}$ modulo two. This is the coefficient of $T^{d-1}$ in $(1+T)^{j-1}$. It is one for $j=q$, since $(1+T)^{q-1}=1+T+\cdots+T^{q-1}$. For $q<j\le 2d-1$, factoring out $1+T^q$ leaves a polynomial of degree less than $d-1$, so the coefficient is zero.
\end{proof}

Two layers of ternary majority on nine distinct inputs have degree four and tolerate three errors. Indeed, $\Maj_3(a,b,c)=ab+ac+bc$, and a failure requires at least two errors in each of two triples. Majority on seven bits has the same degree and tolerance, but all $\binom74=35$ sets of four errors cause a failure.

\begin{proposition}\label{prop:vote-count}
Suppose $\deg f\le4$ and $d(f)\ge4$. At either constant word the number $m$ of sets of four errors causing a failure is the same odd integer, and $m\ge27$. Two layers of ternary majority attain equality. Every voting rule attaining equality depends on exactly nine inputs.
\end{proposition}

\begin{proof}
The proof of \cref{lem:vote-degree} shows that $f(x)$ and $1+f(\one_k+x)$ are homogeneous of degree four. Translation preserves the terms of highest degree, so $f(\one_k+x)=1+f(x)$. Regard the monomials as a family of four-element sets. A word of weight four is accepted exactly when its support belongs to the family. Thus there are $m$ sets, and $m$ is odd since $f(\one_k)=1$. Comparing coefficients in the translation identity shows that each set of one, two or three indices lies in an even number of members of the family.

Discard unused variables. Whenever two variables occur in no common monomial, identify them. The polynomial remains homogeneous of degree four and still satisfies the translation identity, so it still tolerates three errors. Identical terms may cancel, decreasing $m$. Repeat until every pair occurs together. If at most eight variables remain, pad to eight with unused variables. Exactly one word in each complementary pair of weight-four words is accepted, giving $\binom84/2=35$ terms.

Otherwise let $k\ge9$ be the remaining arity. For each pair $i,j$ form the graph whose edges are the pairs completing $\{i,j\}$ to a monomial. It is a nonempty simple graph with an even number of edges and all degrees even, by the conditions on pairs and triples. It therefore has at least four edges. If $d_i$ counts the terms containing $i$, summing over $j\ne i$ gives $3d_i\ge4(k-1)\ge32$. Since $d_i$ is even, $d_i\ge12$. Thus the remaining number of terms is at least $12k/4\ge27$.

The two layers give $3\cdot3^2=27$ choices of two triples and two errors in each. If we start with $27$ terms, no cancellation can occur and we end with nine variables, each in twelve terms. Even before identification, the graph of any pair occurring together has at least four edges and hence at least four vertices incident to edges. Thus every used variable occurs with at least five others, giving $3d_i\ge20$ and hence $d_i\ge8$. The last identification, if any, would have produced a variable in at least sixteen terms. This proves the claim.
\end{proof}

\paragraph{Independent errors.}
Let $X\in\F^k$ have independent coordinates equal to one with probability $p$, and write $\varepsilon_b(f,p)=\Pr[f(b\one_k+X)\ne b]$. Counting minimum-weight failures gives $\max_b\varepsilon_b(f,p)=\Theta_f(p^{d(f)})$ as $p\to0$. Under the hypotheses of \cref{prop:vote-count}, each error probability is $mp^4+O_f(p^5)$. We can compare the probabilities themselves even when the number of inputs grows as $p$ decreases.

\begin{theorem}\label{thm:vote-error}
Let $a(p)=3p^2-2p^3$. For every $k$, every $f:\F^k\to\F$ of degree at most four, and $0<p\le1/2000$,
\[
  \frac{\varepsilon_0(f,p)+\varepsilon_1(f,p)}{2}\ \ge\ a(a(p)).
\]
Two layers of ternary majority attain this bound at both constant words, and hence minimize the larger error probability as well.
\end{theorem}

\begin{proof}
A ternary majority errs with probability $a(p)$, giving the asserted equality by independence. Suppose first that some $r\le3$ errors cause a failure at $b\one_k$. Condition on these $r$ positions of $X$ being one. The remaining error indicator is a polynomial of degree at most four taking value one at zero. To sample the remaining bits, independently leave each bit free with probability $2p$, set the others to zero, and fill the free bits uniformly. After any such restriction the polynomial is nonzero. Fixing all variables outside a monomial of maximum degree preserves that monomial, so at least one of at most sixteen assignments gives value one. The average error is therefore at least $p^r/32\ge p^3/32>27p^4\ge a(a(p))$.

Otherwise \cref{prop:vote-count} applies and the two errors are equal. If $m=27$, discard unused variables. On nine inputs the values are forced at weights below four and above five. By the translation identity, $f$ accepts $27$ words of weight four and $\binom95-27$ words of weight five. These counts determine the error probability for every $p$, so it agrees with that of the two layers.

If $m>27$, choose $29$ terms and let $r\le116$ be the size of the union of their supports. Fix the variables outside this union arbitrarily. All $29$ quartic terms survive. If a term of smaller degree appears, the support of a minimum-degree term gives an accepted word of weight at most three. Otherwise the chosen terms give $29$ accepted words of weight four. In either case the conditional error at zero is at least
\[
  \min\{p^3(1-p)^{r-3},\,29p^4(1-p)^{r-4}\}
  \ \ge\ 29p^4(1-112p)>27p^4.\qedhere
\]
\end{proof}

\paragraph{One wiring for all inputs.}
For any fixed word with error fraction $p$, independent sampling with replacement gives exactly the distribution above. The union bound~\eqref{eq:wiring} shows that degree four suffices to obtain a single map $V:\F^Q\to\F^Q$ satisfying, for both bits $b$ and every $x$,
\begin{equation}\label{eq:restoration}
  \wt(x+b\one_Q)\le\rho_{\mathrm{in}}Q
  \quad\Longrightarrow\quad
  \wt(V(x)+b\one_Q)\le\rho_{\mathrm{out}}Q,
\end{equation}
where $\rho_{\mathrm{in}}=2\rho+\rho^2$ and $\rho_{\mathrm{out}}=\rho-2\rho^2$. This is the requirement on the two voting layers in \cref{prop:gate} in the absence of discrepancies. At level $j$ of our scheme, their composition is $V=V^\ast\circ V_j$.

\begin{proposition}\label{prop:vote-wiring}
Fix $k\ge2$. For all sufficiently small fixed $\rho>0$ depending on $k$ and all sufficiently large $Q$, if $V$ satisfies~\eqref{eq:restoration} and each output depends on at most $k$ inputs, then some output has degree at least four.
\end{proposition}

\begin{proof}
Suppose all degrees are at most three. At least $(1-2\rho_{\mathrm{out}})Q$ outputs are correct on both constant words. For each such output $i$, let $S_i$ be the set of inputs it reads. By \cref{lem:vote-degree}, flipping some set $E_i\subseteq S_i$ of at most two positions causes an error at one of the constant words. Fix a word for which this holds for at least half of these outputs. Include each input independently in a set $E$ with probability $1/2$. For each of these outputs, $\Pr[E\cap S_i=E_i]=2^{-|S_i|}\ge2^{-k}$. Hence some $E$ satisfies at least $2^{-k-1}(1-2\rho_{\mathrm{out}})Q$ of the equalities simultaneously.

For small enough $\rho$ and large enough $Q$ we can select $s=\lfloor\rho_{\mathrm{out}}Q\rfloor+1$ of these outputs. Replace $E$ by the union of the corresponding sets $E_i$. Each selected output still sees exactly the flips in $E_i$, yet the union has size at most $2s\le\rho_{\mathrm{in}}Q$ since $\rho_{\mathrm{in}}-2\rho_{\mathrm{out}}=5\rho^2$. This contradicts~\eqref{eq:restoration}.
\end{proof}

Even without a fan-in bound the conclusion holds whenever a power of two $m$ satisfies $\rho_{\mathrm{out}}Q<m\le\rho_{\mathrm{in}}Q/2$. Take the majority of any $2m-1$ outputs. By~\eqref{eq:restoration} this composition tolerates $2m$ input errors, so \cref{lem:vote-degree} gives degree at least $4m$. The outer majority has degree $m$, forcing some output to have degree at least four. Since $\rho_{\mathrm{in}}>2\rho_{\mathrm{out}}$, the intervals $[2m/\rho_{\mathrm{in}},m/\rho_{\mathrm{out}})$ contain arbitrarily large odd $Q$ as $m$ ranges over powers of two.

\section{Three Ones per Column and a Common Noise Rate}\label{app:common}

We can take all the public noisy labels at the same rate $\tau=\tau_{N_J}$ and give every column of $M=[A\mid C]$ exactly three ones. This statement concerns the lower input and correction blocks of~\eqref{eq:gadget}. The systematic rows and the residual embedding remain as before. The resulting triples are correlated. The search assumption is still on independent uniform triples.

The idea is to replace a column by a path of columns whose sum restores the original column. Each new row forces two consecutive coefficients to agree. In the hiding experiment, the same row masks two consecutive labels with a common random bit. Thus the evaluator uses a whole path at a time, and the only information its labels reveal about the original secret is through their sum.

\paragraph{Expanding a column.}
Let column $j$ of $M$ have weight $w$ and rate $\theta_j$. Replace it by a path consisting of $r_j$ columns, where
\[
  r_j=w+2\lceil\theta_j/\tau\rceil.
\]
Append $r_j-1$ fresh rows, one for each consecutive pair of columns on this path. Each such row has ones on its pair and zeros elsewhere. Number the positions in the original support of column $j$ from $1$ to $w$. Put ones in positions $1$ and $2$ of the first column and in positions $2$ and $w$ of the last column. Give the interior columns one old position each, taking $2,3,\ldots,w-1$ in order and then $r_j-w$ copies of position~$1$. Every column now has weight three. Each old support position occurs an odd number of times, while each new row occurs twice.

Call the expanded matrix $M'=[A'\mid C']$. For each column of $A$, put the first column of its path in $A'$. All other columns belong to $C'$. The paths are specified by the public layout. Summing along each path and dropping the appended rows recovers $M$. Use $M'$ in~\eqref{eq:gadget} to obtain $G'$, extending $P$ by zero rows.

\paragraph{Decomposition.}
Given $x$, compute the original correction $z$ and repeat each coefficient of $(x,z)$ along its entire path. This gives $(x,z')$ with
\[
  M'\colvec{x}{z'}=\colvec{M\colvec{x}{z}}{0}.
\]
In particular, the first $k$ rows retain the same residual. At dimension $N_i$, put $a=1$ for a local correction and $a=t$ for a direct input or a link. Then $w\le 4a$ and $\theta_j=\Theta(a\tau_{N_i})$ uniformly, since $t\tau_{N_i}=o(1)$. As $\tau\le\tau_{N_i}$, we have $r_j\tau=O(\theta_j)$. Hence the bound in~\eqref{eq:decomposition} gives
\[
  \tau\big(\wt(x)+\wt(z')\big)
  =\sum_{j:(x,z)_j=1} r_j\tau
  =O\big(\cost_G(x,z)\big)=o(1).
\]

\paragraph{Hiding.}
We reduce~\eqref{eq:decision} for $G'$ to the same statement for $G$. The sum of the independent errors along path $j$ has rate
\[
  \theta'_j=\frac{1-(1-2\tau)^{r_j}}2
  \ \ge\ \frac{1-\exp(-4\theta_j)}2
  \ \ge\ \theta_j,
\]
where the last inequality holds for $0\le\theta_j\le1/4$, as is the case for large $n$. Given the original challenge, flip each label independently with probability $(\theta'_j-\theta_j)/(1-2\theta_j)$. This raises its error rate to $\theta'_j$ and preserves uniform labels. These rational probabilities have polynomial bit length, so rounding to $n$ binary places incurs negligible total statistical distance.

Now split each adjusted label uniformly into $r_j$ bits with the prescribed sum. To see why this gives the real distribution, fix the original secret row $s$ and all the new errors. The rows added along a path form a basis for the even-parity subspace on that path. Their fresh secret bits therefore make the labels uniform subject to their sum, independently across paths. This sum is precisely the old inner product plus the sum of the new errors.

In the uniform case of the original challenge, every input path has an independent uniform sum, so all its labels are independent uniform bits. This is exactly the effect of replacing just the first label of each input path in the expanded experiment. Indeed, the remaining labels on that path were already jointly uniform and independent of all other paths, even given its sum. All correction paths retain their real distribution.

\paragraph{Size.}
By \cref{sec:parameters}, $\log N_J=O(\log n)$, so $r_j=O(a(N_J/N_i)^{1/5})$. Each gadget $G_i$ has $O(N_i^{7/5})$ input and link columns and $O(tN_i^{7/5})$ local corrections. The total number of expanded columns is therefore
\[
  O\left(tN_J^{1/5}\sum_{i=0}^J N_i^{6/5}\right)=O(tN_J^{7/5}),
\]
using $N_i=2^in$. This preserves the $\Otilde(Dn^3)$ bound on the evaluation key. For encryption, only the bottom direct inputs and local corrections are used. Since every coefficient is constant along its path, it suffices to publish the original bottom columns and the sums of their respective labels. This public compression preserves the encryption algorithm's output and the $\Otilde(n^{8/5})$ bound on the public key. The secret key and ciphertext lengths are unchanged.

\clearpage
\section{Sparse LPN with Any Fixed Sparsity}\label{app:fixed-sparsity}

Fix an integer $d\ge 3$ and write $\alpha_d=(2d+1)/5$ for the sample exponent. In the experiment of \cref{ass:search}, take $q(N)=\lceil N^{\alpha_d}\rceil$ independent uniform $d$-element subsets of $[N]$ in place of the triples. Keep the uniform secret $s\in\F^N$ and the independent errors of rate $\tau_N$ from~\eqref{eq:tau}.

For even $d$, the secrets $s$ and $s+\one_N$ give identical labels since $\one_N^\top A=0$. We therefore ask for recovery up to global complement in this case. Write
\[
  [s]_d =
  \begin{cases}
     \{s\} & \text{if $d$ is odd},\\
     \{s,s+\one_N\} & \text{if $d$ is even}.
  \end{cases}
\]

\begin{corollary}\label{cor:fixed-sparsity}
Suppose that for every polynomial-size circuit family $\mathcal A$ and all sufficiently large $N$,
\[
  \Pr\big[\mathcal A_N(A,s^\top A+e^\top)\in[s]_d\big]\le 2/3.
\]
Then we obtain compact, IND-CPA secure public-key leveled FHE as in \cref{def:fhe}, with bit lengths
\[
  |\mathrm{ct}|=\Otilde(n^{1/5}),\qquad
  |\sk|=\Otilde(n^{6/5}),\qquad
  |\pk|=\Otilde(n^{\alpha_d+1/5}),\qquad
  |\ek|=\Otilde(Dn^{2\alpha_d+1/5}).
\]
\end{corollary}

Each $d$ requires its own search assumption. At $d=3$ we recover \cref{thm:main}. At $d=4$ we use $\lceil N^{9/5}\rceil$ samples and obtain encryption and evaluation keys of $\Otilde(n^2)$ and $\Otilde(Dn^{19/5})$ bits, respectively. The sparsity refers to the LPN samples. Both voting layers still take majorities of three.

\begin{proof}
We adapt the two lemmas of \cref{sec:scale}.

\paragraph{Routing.}
We prove \cref{lem:routing} for $\lfloor N^{\alpha_d}/4\rfloor$ independent uniform $d$-sets with $L_N=\lceil\Lambda N^{1/5}\rceil$, where $\Lambda$ may depend on $d$. Fix $\mathcal T$ of size $\theta=L_N+1$ and use the pools and column roles of \cref{sec:supply}. Write $d=2a+1$ or $2a+2$. In every role require $a-1$ additional coordinates in $\mathcal T$ and $a-1$ additional helpers in $\mathcal W$. For even $d$, require one further helper at each vertex and one further coordinate in $\mathcal T$ in every other role.

Within a single trial, the columns of the two paths and the three closing columns must have pairwise disjoint intersections with $\mathcal T$. For odd $d$, each extra coordinate in $\mathcal T$ offsets one extra helper, preserving the saving of one position. For even $d$, every correction preserves the parity of the weight, so we need to save at least two positions. Each vertex, arc and bridge has $a$ coordinates in $\mathcal T$ and $a$ helpers. Each side has $a$ coordinates in $\mathcal T$ and $a-1$ helpers besides its ports and its coordinate in $\mathcal G$ or $\mathcal G'$. The ports and the two coordinates $g,g'$ cancel as before. Thus each side saves one position. Starting at weight $L_N+1$ we may finish at weight $L_N-1$ or lower.

Put $u=\theta/N$. Keep the quotas of \cref{sec:supply} with
\[
   P=\lfloor\sqrt{N\theta}\rfloor \quad\text{for odd }d,\qquad
   P=\lfloor N/64\rfloor \quad\text{for even }d .
\]
Even after removing $P$ points from any of the seven pools, a constant fraction remains. A vertex requires $a$ coordinates in $\mathcal T$, so a fresh column qualifies with probability $\Omega_d(u^a)$ until the quota is met. Every other role requires two ports from sets of size at least $P/2$. For odd $d$ it also requires $a-1$ coordinates in $\mathcal T$, giving probability $\Omega_d((P/N)^2u^{a-1})=\Omega_d(u^a)$. For even $d$ it requires $a$ coordinates in $\mathcal T$ and $P=\Theta(N)$, giving the same bound. In both cases
\[
                N^{\alpha_d} u^a\asymp\Lambda^{(d-2)/2}P .
\]
Thus a sufficiently large $\Lambda$ gives shortage probability $\exp(-\Omega_d(P))$ as in \cref{sec:supply}.

The scans test how many coordinates of each column lie in $\mathcal T$ without inspecting their identities. By symmetry within the disjoint pools, the graph indices have the same conditional laws as in \cref{sec:coverage}. Even given these indices, the intersections with $\mathcal T$ are independent uniform subsets of the prescribed sizes. Break ties between parallel arcs in scan order. Once both paths are found, reveal and test the intersections for the vertices, arcs, sides and bridge of this trial. Retire both paths' vertices even on a collision. This prevents reuse of any inspected arc, and each matched pair and its bridge are tried only once.

When both graphs satisfy the cut property of \cref{sec:coverage}, each trial still finds both paths with constant conditional probability. Given the paths, at most $a(4\lceil\log N\rceil+5)$ coordinates in $\mathcal T$ are newly revealed, so the collision probability is $O_d((\log N)^2/\theta)=o(1)$. Since $P=\Omega(N^{3/5})$, the failure bound $\exp(-\Omega_d(P/\log N))$ permits a union bound over all $\binom N\theta$ choices of $\mathcal T$. Repeating the step gives~\eqref{eq:routing} simultaneously for all syndromes.

\paragraph{Hiding.}
In the proof of \cref{lem:omitted}, replace the random pair by a fresh uniform $(d-1)$-set in $[N]\setminus\{j,j_0\}$. The same symmetry, union bound and Markov's inequality give $\wt(\widehat r+r)\le\eta N$ with probability at least $1-\eta$, where $\eta=\sqrt{2\delta}$. In the fresh block a vote now uses $d-1$ relative estimates, so its target is
\[
  s_j+(d-1)s_{j_0} =
  \begin{cases}
     s_j & \text{if $d$ is odd},\\
     s_j+s_{j_0} & \text{if $d$ is even}.
  \end{cases}
\]
The reference $j_0$ is common to all coordinates, so the target vector lies in $[s]_d$. The vote error bound becomes $\tau_N+(d-1)\eta N/(N-1)$. Choose $\delta$ sufficiently small in terms of $d$. Since $\alpha_d>1$, the fresh block still fits, and each sample contains $j$ with probability $d/N$. The same tail bounds give overall success at least $1-\eta-o(1)>2/3$, proving the omitted-label bound by contradiction.

Since $t=\omega(\log N)$ at every dimension, \cref{lem:xor} and \cref{sec:local-hybrid} give hiding. The gadget still samples independent uniform secret rows for both parities.

\paragraph{Composition and size.}
Use~\eqref{eq:scale} with the new samples and keep~\eqref{eq:params} and the widths of \cref{sec:parameters}. In each copy $\nu$, use the first $\lfloor N_i^{\alpha_d}/4\rfloor$ columns of $C_i^{(\nu)}$ for routing. There are enough columns since $\alpha_d\ge 7/5$ gives $p_i\le\lfloor N_i^{\alpha_d}/4\rfloor\le q_i-p_i$. The bound $\wt(A_i^{(\nu)} x_i)\le d\wt(x_i)$ changes only the constants in~\eqref{eq:localcost} and~\eqref{eq:rowerror}. The cost remains $o(1)$ and the final residual has weight at most $tL_n\le B$. Applying \cref{thm:composition} and then \cref{thm:generic} gives the scheme.

Each $d$-set takes $O_d(\log N_i)$ bits. Substituting $q_i=\lfloor q(N_i)/2\rfloor$ in~\eqref{eq:size} gives $\Otilde(N_J^{\alpha_d} n^{1/5})=\Otilde(n^{2\alpha_d+1/5})$ bits per level. The encryption key uses only the bottom dimension as in \cref{thm:main}, giving $\Otilde(n^{\alpha_d+1/5})$ bits. The ciphertext and secret-key bounds depend only on $Q$ and $k$.
\end{proof}

\end{document}